\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=26mm,bottom=27mm]{geometry}
\usepackage{xcolor,tikz,booktabs}
\usetikzlibrary{calc}
\definecolor{ink}{HTML}{194560}
\definecolor{rust}{HTML}{974626}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Recovering a horizontal line with angular characters},
pdfauthor={Brice Pouly}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\T}{\mathbb T}
\newcommand{\E}{\mathbb E}
\newcommand{\ind}{\mathbf 1}

\newcommand{\subsect}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\arp}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{\detokenize{#1}}}}

\newcommand{\norm}[1]{\left\|#1\right|}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\A}{\mathcal A}
\newcommand{\B}{\mathcal B}

\newcommand{\F}{\mathcal F}
\newcommand{\U}{\mathcal U}
\newcommand{\V}{\mathcal V}
\newcommand{\W}{\mathcal W}
\newcommand{\LL}{\mathcal L}
\newcommand{\PP}{\mathcal P}
\newcommand{\RR}{\mathcal R}
\newcommand{\NN}{\mathfrak N}
\newcommand{\iii}{\mathrm i}

\DeclareMathOperator{\arsinh}{arsinh}

\begin{document}
\begin{center}
{\LARGE\bfseries Recovering a horizontal line\\[3pt]
with angular characters\par}
\vspace{11pt}
{\large Brice Pouly\par}
\vspace{5pt}
{\small Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}
\begin{abstract}
We use angular characters on a quadratic lattice to recover the
sum of arbitrary coefficients along one line. The angle at each
point is measured from the intersection of its norm curve with
the line. We take one local period to be the reciprocal of the
angular spacing given by the tangent there.

For any fixed integral binary quadratic form of nonsquare
discriminant, we recover the line exactly in a small sector
with smooth radial weights. Under uniform bounds for the
scaled derivatives, the infimum of widths is one period for
complex weights and two for nonnegative weights. We also
consider equal weights over one period, with the starting
frequency uniform on an interval of length $K$. On a box of
size $N$, the sharp condition for a root mean square error
$o(\sqrt N)$ uniformly over bounded coefficients is
$K/N^{4/3}\to\infty$.

For $K$ larger than every fixed power of $N$, the partial
averages with unimodular coefficients give a complex Brownian
bridge after centering and normalization. We obtain a second,
independent Gaussian field near the endpoint and determine the
correction to the block length that minimizes its variance.
A single character on Gaussian ideals gives a different law.
Rational rotations produce a random variance and a shift
that records arithmetic progression means on the line.
For Liouville coefficients these include the still unknown
mean of $\lambda(n^2+1)$.
\end{abstract}
\setcounter{tocdepth}{1}
\makeatletter
\renewcommand*{\l@section}[2]{\addvspace{.22em}\@dottedtocline{1}{0pt}{1.8em}{#1}{#2}}
\makeatother
\tableofcontents
\clearpage
\section{A tangent and one block of characters}\label{sec:line}

How accurately can an average of angular characters recover a
single horizontal line of lattice points? Consider
\[
                   \sum_{N<n\le 2N}\lambda(n^2+1),
       \qquad \lambda(d)=(-1)^{\Omega(d)},
\]
where $\Omega$ counts prime factors with multiplicity.
The summand has a natural extension to the plane,
$\lambda(n^2+m^2)$. Angular characters on Gaussian ideals are
well suited to sectors. An angular interval that contains $n+\iii$
at one radius may contain a point on another line at a different
radius. There is a way to make the desired line stationary.

Write $e(t)=\exp(2\pi\iii t)$ and use natural logarithms.
For $z=n+\iii m$, $n>0$, set $r=|z|$ and define
\begin{equation}\label{eq:tangent}
 \phi_z=\arg z-\arcsin(1/r),\qquad
 e(\theta_z)=\exp(4\iii\phi_z).
\end{equation}
The phase at frequency $k$ is the product of the usual angular
character $\exp(4\iii k\arg z)$ and a factor depending only on the
norm. Equivalently, $z=(\sqrt{r^2-1}+\iii)\exp(\iii\phi_z)$.
Thus $\phi_z$ is the angle of the oriented tangent to the unit circle
through $z$ with positive coordinate along the tangent.
It vanishes at every point $n+\iii$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.04,>=stealth]
 \coordinate (O) at (0,0);
 \coordinate (P) at (110:1);
 \coordinate (Z) at ($(P)+(20:4.5)$);
 \coordinate (Q) at (4.5,1);
 \draw[->,gray] (-1.35,0)--(5.45,0) node[below,black] {$n$};
 \draw[->,gray] (0,-1.23)--(0,3.04) node[left,black] {$m$};
 \draw[ink,thick] (0,0) circle (1);
 \pgfmathsetmacro{\radZ}{sqrt(4.5*4.5+1)}
 \pgfmathsetmacro{\angQ}{atan(1/4.5)}
 \draw[gray,dashed] (38:\radZ) arc[start angle=38,end angle=5,radius=\radZ];
 \draw[ink,thick] (-1,1)--(5.27,1) node[right] {$m=1$};
 \draw[rust,thick] ($(P)+(200:.51)$)--($(P)+(20:5.62)$);
 \draw[thin] (P)--(O)--(Z) (O)--(Q);
 \draw[thin,gray] (O)--(0,1);
 \draw[rust] (\angQ:2.25) arc[start angle=\angQ,delta angle=20,radius=2.25];
 \node[rust] at (22.5:1.75) {$\phi_z$};
 \fill (O) circle (1.45pt) node[below left] {$0$};
 \fill[ink] (Q) circle (1.8pt) node[below right] {$(\sqrt{r^2-1},1)$};
 \fill[rust] (Z) circle (1.8pt) node[above left] {$z$};
 \fill[rust] (P) circle (1.65pt);
 \fill[ink] (0,1) circle (1.65pt);
\end{tikzpicture}
\caption{The two points on the dashed circle have the same norm.
Rotating the horizontal tangent and its marked point by $\phi_z$
gives the other tangent and $z$. The diagram uses real coordinates.}
\label{fig:tangent}
\end{figure}

At fixed $r$ the reciprocal of the derivative of
$2\arcsin(m/r)/\pi$ at $m=1$ is $\pi\sqrt{r^2-1}/2$.
Use the nearest integer $J_r$ as the length of a block of
consecutive characters. For fixed $m$ and $n\asymp N$,
\[
                 J_r\theta_z=m-1+O_m(N^{-1}).
\]
A complete block therefore has small average on the nearby lines
other than $m=1$. The sum of the errors over the rest of the plane
is a different question. We first ask how long a frequency interval
is needed for small mean square error. A second question is
whether a change of weights allows exact recovery at a single
starting frequency. The answer depends on whether the weights
must be real. We then study the fluctuations during the block
and the arithmetic information retained by a single character.

\subsect{Both signatures}
Fix an integral binary quadratic form
\[
 Q(n,m)=an^2+bnm+cm^2,\qquad
 a>0,\qquad D=b^2-4ac\ \text{not a square}.
\]
We do not assume primitivity. In $F=\Q(\sqrt D)$ take
$\sqrt D=\iii\sqrt{|D|}$ if $D<0$ and the positive square root
otherwise. At $z=(n,m)$ put
\begin{equation}\label{eq:coordinates}
 X=2an+bm,\quad R=X^2-Dm^2=4aQ(n,m),\quad x=\sqrt{R+D},
 \qquad u_z=X+m\sqrt D .
\end{equation}
Here and below $X,R,x$ can carry a subscript $z$. We use
$N<n\le 2N$, $|m|\le\delta N$ with $\delta>0$ sufficiently small
in terms of $Q$. Implied constants may depend on $Q$ and the
fixed sector throughout. In particular $X,x\asymp N$, $R\asymp N^2$.
Define
\begin{equation}\label{eq:UV}
 U_z=\frac{X+m\sqrt D}{X-m\sqrt D},\qquad
 V_R=\frac{x-\sqrt D}{x+\sqrt D},\qquad
 e(\theta_z)=\chi(U_z V_R).
\end{equation}
For $D<0$ let $w$ be the number of roots of unity of $F$.
For $D>0$ let $\varepsilon>1$ generate its totally positive units.
The character on the circle or the positive real axis, respectively,
and the length constant are
\begin{equation}\label{eq:chi}
 (\chi(u),L)=
 \begin{cases}
  (u^{w/2},\,4\pi a/(w\sqrt{|D|})), &D<0,\\
  (e(\log u/(2\log\varepsilon)),\,2a\log\varepsilon/\sqrt D),&D>0.
 \end{cases}
\end{equation}
In particular $\chi(U_z)$ is unchanged by multiplying $u_z$ by a
unit in the first case or a totally positive unit in the second.
The correction $\chi(V_R)$ has no multiplicativity requirement.

Put $A=\arcsin$ if $D<0$ and $A=\arsinh$ otherwise.
The choice of representative for the phase and the period are given by
\begin{equation}\label{eq:period}
 \frac{Lx}{2a}\theta_z
    =\frac{x}{\sqrt{|D|}}
       \left(A\left(m\sqrt{|D|/R}\right)-A\left(\sqrt{|D|/R}\right)\right),
 \qquad J_R=\left\lfloor\frac{Lx}{2a}+\frac12\right\rfloor .
\end{equation}
Indeed, the angle or half logarithm for $u_z$ is the first $A$-value,
and the reference point $(x,1)$ gives the second.
This also checks the normalization of \eqref{eq:chi}.
Take $\delta$ small enough that $|\theta_z|\le 1/4$.
Now $\theta_z=0$ exactly on $m=1$, and $|\theta_z|\asymp |m-1|/N$
elsewhere. For $n^2+m^2$ we recover \eqref{eq:tangent}, with
$R=4r^2$ and $L=\pi/2$.

\subsect{Accuracy at the end of the block}
For $J$ a positive integer write
\[
 D_{J,t}(\theta)=\frac{1}{J}
      \left(\sum_{1\le h\le\lfloor Jt\rfloor}e(h\theta)
       +\{Jt\}\, e((\lfloor Jt\rfloor+1)\theta)\right)
                   \qquad(t\ge0).
\]
The braces denote fractional part. All coefficients $a_z$ in the
paper are deterministic. They may depend on the parameters and
on the frequency interval, and are fixed before $k$ is chosen.
The parameter $N$ tends to infinity through integers and $\E_I$
denotes the uniform average over an interval $I$ of $K$ consecutive
integers. Write
\begin{equation}\label{eq:error}
 E_k=\frac{1}{\sqrt N}\left(
   \sum_{\substack{N<n\le2N\\ |m|\le\delta N}}
   a_z e(k\theta_z)D_{J_R,1}(\theta_z)
                -\sum_{N<n\le2N}a_{n,1}\right).
\end{equation}

\begin{thm}\label{thm:end}
For $K\ge N$, uniformly in the position of $I$,
\begin{equation}\label{eq:sharp}
       \sup_{|a_z|\le1}\E_I |E_k|^2
                 \asymp_{Q,\delta} N^{-2/3}(1+N^2/K).
\end{equation}
The same holds if the supremum is restricted to $|a_z|=1$.
If $K/N^2\to\infty$, uniformly for every choice with $|a_z|=1$,
\begin{align}
  \E_I |E_k|^2&\sim N^{-2/3}\mathfrak c_Q,                         \label{eq:endconstant}\\
  \mathfrak c_Q&=\int_1^2\int_{\R}
   \left(\frac{\sin(\pi D y^3/(24a^2 v^2))}{\pi y}\right)^2
                                                    \dd y\dd v.  \notag
\end{align}
\end{thm}

Thus $K/N^{4/3}\to\infty$ is necessary and sufficient for
recovery in root mean square up to $o(\sqrt N)$ before normalization,
uniformly for bounded coefficients. Shorter intervals with $K<N$
cannot improve the worst case. Cover a block of $N$ frequencies
by at most $\lceil N/K\rceil$ blocks of length $K$, and translate
a block with large mean square onto $I$ by multiplying each
coefficient by an appropriate power of $e(\theta_z)$.

With $a_z=\lambda(Q(n,m))$, \eqref{eq:endconstant} gives a root
mean square error asymptotic to $\sqrt{\mathfrak c_Q}\,N^{1/6}$ for
the unnormalized sum on the line. In particular this applies to
$\lambda(n^2+1)$. Equation \eqref{eq:sharp} gives the same upper
bound in this range for the M\"obius function.
The lower bound in \eqref{eq:sharp} concerns free coefficients.
It does not prescribe a shortest interval for Liouville.
None of these estimates bounds the sum on the line itself.

Theorem~\ref{thm:optimal} determines the best continuous radial
adjustment to the length at the scale of $N^{1/3}$ characters.
First we ask what is possible with smooth weights.

\section{Exact recovery with smooth radial weights}\label{sec:windows}

We now keep the starting frequency fixed. Allowing weights that
vary smoothly along the block changes both the attainable error
and the question of optimality. Width in this section is always
measured in local periods, before rounding. The smoothness
in the radial variable will be uniform after scaling by $N$.

Write $l=m-1$ and put
\[
           v=\frac{x}{2aN},\qquad P=P(v)=LNv .
\]
Thus $P=Lx/(2a)$, and $1/2\le v\le3$ on our sector. At fixed
$R=x^2-D$ the spacing formula \eqref{eq:period} becomes
\begin{equation}\label{eq:p}
      P\theta_z=p_v(l),\qquad
      p_v(l)=\int_0^l\left(1+\frac{D(u^2+2u)}{(2aNv)^2}\right)^{-1/2}\dd u .
\end{equation}
Indeed, the derivative of the right side of \eqref{eq:period}
in $m$ at fixed $R$ is $x/\sqrt{R+Dm^2}$.

For a weight $w_N(v,y)$ with compact support in $y$, define
\begin{equation}\label{eq:sample}
 F_{N,v}(t)=\frac1P\sum_{h\in\Z} w_N(v,h/P)e(ht/P).
\end{equation}
We call the length of the smallest closed interval containing
all the supports in $y$ the width of the family. We measure
$C^j$ norms in both variables on $[1/2,3]\times\R$.

For the circle, the two neighbors of the reference line
already explain the difference between real and complex weights.
A real weight that removes both neighbors forces zeros at
\[
          p_v(1)=1+\frac{2}{3(Nv)^2}+O(N^{-4}),\qquad
         -p_v(-1)=1-\frac{1}{3(Nv)^2}+O(N^{-4}).
\]
Indeed the second zero follows by conjugation from the line
$m=0$, while the first comes from $m=2$. In the limit
they give a double zero at one. With complex weights, only
the first of these two nearby zeros is required.

\begin{thm}\label{thm:exact}
For each $\epsilon>0$ there is $\delta_0>0$ depending only on
$Q,\epsilon$ such that, for all sufficiently large $N$,
there are smooth weights satisfying
\begin{equation}\label{eq:annihilate}
       F_{N,v}(p_v(l))=\ind_{l=0}
      \quad(1/2\le v\le3,\quad l\in\Z,\quad |l|\le\delta_0 N).
\end{equation}
They can be chosen in either of the following ways.
\begin{enumerate}
\item They are supported in $|y|\le(1+\epsilon)/2$,
$\Re w_N\ge0$ and $|\Im w_N|\ll N^{-2}\Re w_N$.
\item They are real, even in $y$, nonnegative and supported in
$|y|\le1+\epsilon$.
\end{enumerate}
In either case $w_N(v,y)=w_0(y)+O_j(N^{-2})$ in each $C^j$
norm for a fixed smooth function $w_0$.

Conversely, suppose the weights are uniformly bounded in $C^3$
and that for each fixed $l$ we require \eqref{eq:annihilate}
only at the lattice points $N<n\le2N$, $m=1+l$, with uniform
error $o(1)$. Their width must exceed one. For real weights
and error $o(N^{-2})$ it must exceed two. The latter conclusion
still holds if $\|\Im w_N\|_\infty=o(N^{-2})$.
\end{thm}

In particular the infima for exact recovery are one and two.
The imaginary part needed below width two can be very small.
The first choice has $P^{-1}\sum_h|w_N(v,h/P)|=1+O(N^{-4})$
by the pointwise bound and the mass at zero.

For every integer $k$ and every coefficient array, either choice
gives
\begin{equation}\label{eq:idline}
 \sum_{\substack{N<n\le2N\\ |m-1|\le\delta_0 N}}
   \frac{a_z}{P}\sum_{h\in\Z} w_N(v,h/P)e((k+h)\theta_z)
                =\sum_{N<n\le2N} a_{n,1}.
\end{equation}
Here $P,v$ depend only on $R$ at fixed $N$. The integer $k$
can even be chosen separately for each norm. In particular
the block can be placed entirely at positive frequencies.
One can also restrict the identity to any subset of the box
by putting the other coefficients equal to zero.

\begin{proof}[Construction in Theorem~\ref{thm:exact}]
For the first choice use two smooth even functions $b_0,b_1$
of mass one, supported on $[-\epsilon/2,\epsilon/2]$ and
$[-\epsilon/4,\epsilon/4]$ respectively and strictly positive
on the interiors. Put
\[
  g_j=\ind_{[-1/2,1/2]}*b_j,\qquad
  G_j(t)=\int_\R g_j(y)e(ty)\dd y,\qquad
  G_{j,P}(t)=\sum_{s\in\Z}G_j(t+sP).
\]
Each $G_j$ is real with $G_j(l)=\ind_{l=0}$ for integral $l$.
The function $g_0$ has a positive lower bound on the support of
$g_1$. With $\mathcal I=\{l\in\Z:|l|\le\delta_0 N\}$ seek
\begin{equation}\label{eq:wcomplex}
 u_N(v,y)=g_0(y)+g_1(y)\sum_{r\in\mathcal I}A_r(v)e(-p_v(r)y).
\end{equation}
Poisson summation in \eqref{eq:sample} reduces the problem to
the real linear system $\mathcal M A=b$ with
\[
 \mathcal M_{lr}=G_{1,P}(p_v(l)-p_v(r)),\qquad
 b_l=\ind_{l=0}-G_{0,P}(p_v(l)).
\]
At integer nodes without periodization the matrix is the identity.
The nodes here can move by much more than one. What matters for
the matrix is their relative displacement.

Indeed by \eqref{eq:p}, for every integer $j\ge0$,
\begin{align}
  |\partial_v^j(p_v(l)-l)|&\ll_j |l|^3/N^2, \notag\\
  |\partial_v^j(p_v(l)-p_v(r)-l+r)|&\ll_j \delta_0^2 |l-r| .
                                                        \label{eq:relshift}
\end{align}
Take $\delta_0$ small enough that the arguments in the system
are in $[-P/2,P/2]$. Every translated term with $s\ne0$
costs $O_{j,B}((|s|N)^{-B})$, including after any fixed
number $j$ of $v$ derivatives, by rapid decrease of the
transforms and their derivatives. For the zero translate use
\eqref{eq:relshift} and the mean value theorem. The segment
from $p_v(l)-p_v(r)$ to $l-r$ stays at distance
$\gg|l-r|$ from zero for distinct indices. Hence for all $B>0$,
\begin{align}
   |\partial_v^j b_l|&\ll_{j,B} N^{-2}(1+|l|)^{-B}, \notag\\
   |\partial_v^j(\mathcal M_{lr}-\ind_{l=r})|
       &\ll_{j,B}(\delta_0^2+N^{-2})(1+|l-r|)^{-B}.  \label{eq:rapid}
\end{align}
Constants here may also depend on $Q,\epsilon$.

With $j=0$ and $B=2$, fix $\delta_0$ so that for large $N$
the absolute row sums of $\mathcal M-\mathrm{Id}$ are at most
$1/2$. Then $\|\mathcal M^{-1}\|_{\infty\to\infty}\le2$.
We claim that
\begin{equation}\label{eq:rapidA}
             |\partial_v^j A_l|\ll_{j,B} N^{-2}(1+|l|)^{-B}.
\end{equation}
First multiply row $l$ by $l^q$ for nonnegative integers $q$.
Commuting this factor through the matrix costs
\[
       l^q-r^q=\sum_{i<q}\binom qi (l-r)^{q-i}r^i .
\]
By \eqref{eq:rapid} each resulting matrix with entries
$(l-r)^{q-i}\mathcal M_{lr}$ has bounded absolute row sums.
Thus induction on $q$ proves the assertion for $j=0$.
Differentiate the system and repeat. Each derivative on the
matrix leaves a lower derivative of the unknowns, with all
polynomial weights already controlled. This proves
\eqref{eq:rapidA} without changing $\delta_0$.

By \eqref{eq:wcomplex} and \eqref{eq:rapidA} the correction is
$O_j(N^{-2})$ in every $C^j$ norm, and it is supported where
$g_0$ has a positive lower bound. This proves the first choice
with $w_N=u_N$. The real coefficients give
$u_N(v,-y)=\overline{u_N(v,y)}$.

For the second choice use the discrete convolution
\begin{equation}\label{eq:convolution}
 w_N(v,y)=\frac1P\sum_h
      \Re\big(u_N(v,h/P)\overline{u_N(v,y-h/P)}\big).
\end{equation}
Each summand is nonnegative by the relative bound for the
imaginary part. The weight is even and has the asserted support.
On the grid $y=l/P$ the sum inside the real part is real by the
exchange $h\leftrightarrow l-h$. Its sampled transform is thus
$F(t)\overline{F(-t)}$ where $F$ is the sampled transform
of $u_N$. The first factor gives all the required zeros.
For smoothness, replacing both $u_N$ by $g_0$ costs
$O_j(N^{-2})$ by direct differentiation. Replacing the sum of
products of $g_0$ by the integral costs $O_{j,B}(N^{-B})$
by Poisson summation, uniformly with derivatives by compact
support and smoothness. Thus the leading weight is $g_0*g_0$.
\end{proof}

\begin{proof}[Lower bounds in Theorem~\ref{thm:exact}]
For each fixed $l$ the functions $F_{N,v}(p_v(l))$ have bounded
$C^3$ norm in $v$, by differentiating $O(N)$ terms of size
$O(1/N)$ with the same bound on their derivatives.
For $m=1+l$ the nodes in the hypothesis are
\[
        v_{n,m}=\frac{\sqrt{(2an+bm)^2-D(m^2-1)}}{2aN}.
\]
Fix a single $v\in(1,2)$. The spacing near $v$ is comparable
to $1/N$. Interpolation at three consecutive nodes around $v$
has bounded coefficients and error $O_l(N^{-3})$ by Taylor's
theorem. Thus the assumed precision holds at this same $v$
for every fixed $l$. This step is needed because the lattice
points used on two different lines generally have different norms.

Take a subsequence on which $w_N(v,\cdot)$ converges in $C^2$
to a function $w$ supported on the same interval. At bounded
$t$ the transforms in \eqref{eq:sample} and their first
derivatives converge uniformly to the corresponding integrals,
by Riemann summation. In particular
\[
                  \int_\R w(y)e(ly)\dd y=\ind_{l=0}.
\]
By uniqueness of Fourier coefficients the periodization of $w$
with period one is identically one. This requires width at
least one, and equality is impossible by continuity at the edges.

Now let the weights be real and take the finer precision.
By conjugation the sampled transform is $o(N^{-2})$ at
both $p_v(l)$ and $-p_v(-l)$ for every fixed $l\ne0$.
These nodes approach the same integer $l$, with
\[
              p_v(l)+p_v(-l)=-\frac{Dl^2}{(2aNv)^2}+O_l(N^{-4})
\]
by \eqref{eq:p}. Their divided difference tends to zero.
Thus the periodization of $yw(y)$ is a constant, say $b$.
If the width is strictly between one and two, there is an
open arc with just one lift in the support interval. On this
arc the two identities require that lift to be constant.
If the interval is $[a_0,a_0+2]$, then for $0<t<1$
the two values at $a_0+t$ and $a_0+t+1$ sum to one and have
first moment $b$. Vanishing at the endpoints gives $b=a_0+1$.
Solving gives the values $t$ and $1-t$ respectively.
This forces a translated triangle function, contrary to $C^2$
regularity. Finally an imaginary part $o(N^{-2})$ can be
removed from \eqref{eq:sample} at the cost of the same error.
\end{proof}

\subsect{A signed identity on Gaussian ideals}
In the case $Q=n^2+m^2$ take representatives of the nonzero
ideals of $\Z[\iii]$ with $-\pi/4<\arg z\le\pi/4$.
Here $v=\sqrt{|z|^2-1}/N$ and $P=\pi Nv/2$.
For $1\le v\le2$, points with $|m-1|>\delta_0 N$ have
$\theta_z$ in \eqref{eq:tangent} at distance $\gg_{\delta_0}1$
from the integers. Their weights \eqref{eq:sample} at $P\theta_z$
are $O_A(N^{-A})$ for all $A$ by Poisson summation.
For the remaining points \eqref{eq:annihilate} applies even near
the ends of the annulus. It imposes no integrality on the
reference abscissa $Nv$.

Let $\lambda_F$ be the completely multiplicative function
equal to $-1$ on prime ideals. For $n+\iii$ no inert prime
can divide the generator, since it would divide the imaginary
coordinate. Every prime ideal factor therefore has prime norm
and $\lambda_F((n+\iii))=\lambda(n^2+1)$.
For $W\in C_c^\infty(1,2)$ and either of our weights we obtain,
for every integer $k$,
\begin{equation}\label{eq:arith}
 \sum_n W(n/N)\lambda(n^2+1)=
 \sum_{(z)}\lambda_F((z))\frac{W(v)}P\sum_h
       w_N(v,h/P)e((k+h)\theta_z)+O_A(N^{-A}).
\end{equation}
The ideal sum here is over the annulus just specified.
The error is uniform in $k$, since the phase at $k$ has modulus one.

Writing $\xi_j((z))=\exp(4\iii j\arg z)$, the factor
$e(j\theta_z)$ is $\xi_j((z))$ times a radial function.
For each fixed $j$, the Dirichlet series of $\lambda_F\xi_j$
is $L(2s,\xi_{2j})/L(s,\xi_j)$ for $\Re s>1$ by the Euler
factors. Thus \eqref{eq:arith} involves a signed sum of
Hecke coefficients with smooth radial weights.
A bound $o(N)$ on its right for every such $W$, for one
choice of $k$ at each $N$, would give cancellation of
$\lambda(n^2+1)$ by approximation at the ends and dyadic
summation. The identity itself gives no such bound.

\section{The bridge and the fluctuations near its endpoint}\label{sec:fields}

We count time in units of one block at each norm. Even two points
on the same line need not use the same number of characters.
This normalization keeps the horizontal lines at integral
frequencies as the abscissa changes.

Let $1\le M\le N$ be an integer, $1\le H\le\delta N$, and define
on the unit square
\begin{equation}\label{eq:process}
 \W_N(u,t)=\frac{1}{\sqrt M}
 \sum_{N<n\le N+uM}^{*}\ \sum_{|m|\le H}
    a_z\big(e(k\theta_z)D_{J_R,t}(\theta_z)-t\ind_{m=1}\big).
\end{equation}
The star includes the next integer with weight $\{uM\}$.
In particular $\W_N(1,1)=E_k$ for $M=N$ and $H=\delta N$.
The sum with no subtraction consists of $\W_N$ plus the function
\[
           (u,t)\longmapsto
            \frac{t}{\sqrt M}\sum_{N<n\le N+uM}^{*} a_{n,1}.
\]
It is useful to retain this formula even when the size of the
coefficient of $t$ is unknown.

A circular complex Gaussian field is centered and has zero
covariances without conjugation. We normalize a standard complex
Gaussian $G$ by $\E|G|^2=1$. The complex Kiefer process $\W$ is
the continuous circular Gaussian field of covariance
\begin{equation}\label{eq:kiefer}
       \E\W(u,t)\overline{\W(u',t')}
       =\min(u,u')\big(\min(t,t')-tt'\big).
\end{equation}
It can be written as $\B(u,t)-t\B(u,1)$ for a standard complex
Brownian sheet $\B$. Its two real components are independent
copies of the real Kiefer process \cite{Kiefer} divided by $\sqrt2$.

\begin{thm}\label{thm:bridge}
Let $M,H\to\infty$ at arbitrary rates within the ranges above.
Assume $|a_z|=1$ and
\begin{equation}\label{eq:long}
                         \frac{\log K}{\log N}\longrightarrow\infty .
\end{equation}
Then $\W_N$ converges in law to $\W$ in $C([0,1]^2,\C)$ with the
uniform norm. All fixed mixed moments at finitely many points
converge as well. If $|a_z|\le1$ one still has
$\sup_{0\le u\le1}|\W_N(u,1)|\to0$ in probability.
These conclusions hold for every sequence of starting intervals $I$.
\end{thm}

For instance, on taking $M=\lfloor\log\log N\rfloor$,
$H=\lfloor\log N\rfloor$ and $Q(n,m)=n^2-2m^2$, the limit at $u=1$
is the same complex Brownian bridge as for the full box and
$Q(n,m)=n^2+m^2$. No averaging over the quadratic forms is involved.
The long interval in \eqref{eq:long} is used to compare moments of
every fixed order. Theorem~\ref{thm:end} uses only second moments.

\subsect{The next scale}
The endpoint has a fluctuation that disappears in
Theorem~\ref{thm:bridge}. Put $Y=N^{2/3}$ and use \eqref{eq:process}
also just beyond $t=1$. For $B>0$ fixed define
\begin{equation}\label{eq:local}
        \LL_N(u,s)=\sqrt Y\,\W_N(u,1+s/Y),
                 \qquad 0\le u\le1,\quad -B\le s\le B .
\end{equation}
For $0\le\ell\le1$ put
\begin{equation}\label{eq:kernel}
 P_s(v,y)=\frac{e(sy-\alpha(v)y^3)-1}{2\pi\iii y},\qquad
    \alpha(v)=\frac{D}{24a^2(1+\ell v)^2},\qquad P_s(v,0)=s .
\end{equation}

\begin{thm}\label{thm:local}
Under the assumptions of Theorem~\ref{thm:bridge} with $|a_z|=1$,
assume also that $M/N\to\ell$ and $H/Y\to\infty$.
Then $(\W_N,\LL_N)$ converges jointly in the product of the uniform
topologies to independent continuous fields $(\W,\LL)$.
The field $\LL$ is circular Gaussian with covariance
\begin{equation}\label{eq:localcov}
 \E\LL(u,s)\overline{\LL(u',s')}
       =\int_0^{\min(u,u')}\int_\R
              P_s(v,y)\overline{P_{s'}(v,y)}\dd y\dd v .
\end{equation}
Convergence holds for every fixed mixed moment at finitely many
points. In particular for $M=N$, $\LL_N(1,0)$ converges to
$\sqrt{\mathfrak c_Q}\,G$.
\end{thm}

The two fields in this theorem use the same random integer $k$.
The first comes from finitely many lines after an approximation,
the second from $|m-1|\asymp N^{2/3}$. They use many of the same
quadratic fields. Independence requires control of the conditional
covariance between these two sets.

The increments of $\LL$ have a simple description. In
$P_s-P_0$ the cubic term factors out as a common phase.
By Plancherel, with $\Delta_s(u)=\LL(u,s)-\LL(u,0)$,
\[
  \E\Delta_s(u)\overline{\Delta_{s'}(u')}
     =\min(u,u')\frac{|s|+|s'|-|s-s'|}{2}.
\]
Thus at fixed $u>0$ these increments give a two-sided complex
Brownian motion multiplied by $\sqrt u$. One cannot in general
choose its starting value independently of the increments.
For example if $\ell=0$, independence on the whole real axis
would make the nonzero function $P_0$ orthogonal to the transforms
of every oriented interval $[0,s]$ multiplied by the same cubic
phase. Their linear span is dense in $L^2(\R)$.

\subsect{A constant block length}
If all points in \eqref{eq:process} use $\lfloor LN\rfloor$,
the main covariance for $M/N\to\ell$ becomes
\begin{equation}\label{eq:fixed}
       \int_0^{\min(u,u')}
        \big((1+\ell v)\min(t,t')-tt'\big)\dd v.
\end{equation}
In particular the variance at $(1,1)$ tends to $\ell/2$.
Section~\ref{sec:limits} proves this at the same time as
Theorem~\ref{thm:bridge}. The dependence on $R$ in \eqref{eq:period}
is responsible for closing the bridge over an interval of
macroscopic length.

\section{What a single character retains}\label{sec:single}

There is an arithmetic distinction between one character and a
block. For a single character, even the fluctuation after removing
all the repeated directions can have a random variance.
We describe it on a full annulus of Gaussian ideals.

Let $\A_N$ consist of nonzero Gaussian integers modulo units with
$N<\sqrt{|z|^2-1}\le2N$. Use \eqref{eq:tangent}, which gives
$e(\theta_z)$ independently of the choice of associate.
For a function $f$ on the positive integers with $|f|=1$, put
\begin{equation}\label{eq:single}
        A_k(f)=\frac{1}{N}\sum_{z\in\A_N}f(|z|^2)e(k\theta_z).
\end{equation}
For $q$ odd and $b^2\equiv-1\bmod q$ write
\begin{equation}\label{eq:bias}
 M_{q,b}=\frac1N\sum_{\substack{N<n\le2N\\n\equiv b\bmod q}} f(n^2+1).
\end{equation}
Include $(q,b)=(1,0)$. A rational rotation $r_{q,b}$, unique up to
a unit, has denominator $q$ and satisfies
\[
           r_{q,b}(n+\iii)\in\Z[\iii]\quad
                 \Longleftrightarrow\quad n\equiv b\bmod q .
\]
For example, $(3+4\iii)/5$ gives $b=3$ modulo 5, since
$(3+4\iii)(n+\iii)=(3n-4)+(4n+3)\iii$.
The classification is proved in Section~\ref{sec:rotations}.

For each prime $p\equiv1\bmod4$, choose a Gaussian prime
$\pi_p$ over $p$, and let $Y_p$ be independent variables uniform
on the unit circle. Write, up to a unit,
\[
 r_{q,b}=\prod_{p\mid q}(\pi_p/\bar\pi_p)^{j_p},
       \quad |j_p|=v_p(q),\qquad Y_{q,b}=\prod_{p\mid q}Y_p^{j_p}.
\]
Define, using the same variables in both expressions,
\begin{equation}\label{eq:product}
 \RR_N=\sum_{q,b} M_{q,b}Y_{q,b},\qquad
 \PP=\prod_{p\equiv1\bmod4}\frac{1-p^{-2}}{|1-Y_p/p|^2}.
\end{equation}
The first sum is finite because $q$ must divide at least one of
the integers $n^2+1$. The product converges almost surely to a
positive random variable of mean one.

\begin{thm}\label{thm:one}
Assume \eqref{eq:long}. For an interval $I$ as in
Theorem~\ref{thm:end} the law of $A_k(f)$ is at bounded Lipschitz
distance $o(1)$ from the law of
\begin{equation}\label{eq:mixture}
             \RR_N+\sqrt{C\PP}\,G,\qquad C=3\pi/4 ,
\end{equation}
where $G$ is standard complex Gaussian and independent of all $Y_p$.
The difference of the corresponding mixed moments of any fixed
order tends to zero. The assertions are uniform in $I$ and $f$.

One can include the fields of Theorem~\ref{thm:local} for
$Q=n^2+m^2$ and $M=N$, using the same $k$. The joint law is then
at distance $o(1)$ from the product of the law in \eqref{eq:mixture}
and the two limiting field laws.
\end{thm}

Bounded Lipschitz distance uses the supremum of differences of
expectations over functions bounded by one with Lipschitz constant
at most one. For the joint comparison we use the sum metric
with the two uniform norms. The coefficients in the fields are
allowed to be different from $f$. In particular the result
describes the dependence on the common frequency even when the
coefficient arrays agree on the overlap.

\begin{cor}\label{cor:test}
For any one fixed $t>0$ the condition
\begin{equation}\label{eq:gausstest}
        \E_I\exp(-t|A_k(f)|^2)\longrightarrow
                   \E(1+t C\PP)^{-1}
\end{equation}
is equivalent to $M_{q,b}\to0$ for every fixed pair in
\eqref{eq:bias}. If these means vanish in the limit, then
\[
       \lim_{N\to\infty}\E_I |A_k(f)|^4
            =2C^2\prod_{p\equiv1\bmod4}\frac{1+p^{-2}}{1-p^{-2}}
            >2C^2 .
\]
\end{cor}

For $f=\lambda$, the right side of the equivalence asks for
cancellation of $\lambda((qn+b)^2+1)$ for the indicated progressions,
including the original polynomial at $q=1$. The equivalence on
passing from dyadic sums to initial intervals follows by summing
dyadic intervals and allowing $O_q(1)$ changes at the ends.
The criterion involves a family of fixed polynomials.
Theorem~\ref{thm:end} isolates the single line.
Neither argument establishes cancellation on that line.

\subsect{Related work}
The interpolation in Section~\ref{sec:windows} is related to
the theory of nonharmonic Fourier series. Divided differences
of exponentials occur for close frequencies in the work of
Ullrich \cite{Ullrich} and Avdonin and Ivanov \cite{AI}.
Adcock, Gataric and Hansen \cite{AGH} study nonuniform sampling
with derivatives and groups of nearby measurements. In our
problem the two frequencies come from opposite displacements
from the chosen line. Real weights force both zeros.
We need a finite discrete construction with uniform derivatives
in a radial parameter and with control of the signs of the weights.
The lower bound has to recover the two constraints from different
sets of lattice radii. The resulting limit conditions on the
Fourier transform and its derivative are the Strang--Fix
conditions of orders one and two \cite{SF}. The corresponding
support bounds on the integer grid are classical. See
Ron \cite{Ron} and Blu, Thévenaz and Unser
\cite[Theorem 1 and footnote 2]{BTU}. We give the short
periodization argument for the two orders needed here.

Cellarosi and Marklof \cite[Theorems 1.3 and 1.4]{CM}
obtained a continuous process with polynomial tails for
quadratic Weyl sums with a random real parameter.
Kowalski and Sawin \cite[Theorems 1.1 and 1.3]{KS}
obtained random Fourier series from paths of exponential sums,
with different modes coming from translates of complete sums.
Their two theorems concern finite dimensional distributions
of Kloosterman paths and functional convergence for a cubic
exponential sum, respectively.
Hussain \cite[Theorem 1.1]{Hus} obtained limiting laws for
Dirichlet character paths involving random multiplicative
coefficients. In \eqref{eq:process} we sum in the character
index itself. Each nonzero Fourier mode in the limit comes from
one horizontal line and acquires its Gaussian law by summing along
that line. The zero mode is exactly the line used to define the
reference angle.

For angular characters on Gaussian ideals we use the normalization
of Rudnick and Waxman \cite[\S4.1]{RW}. Their variance concerns
counts of prime angles in short arcs. El-Baz, Marklof and
Vinogradov \cite{EMV} and Kim and Marklof \cite{KimM} study
correlations of directions to the points of affine lattices.
Here the angle is that of a tangent, and we need to count both
the distinct close directions and the multiplicities of exact
coincidences. Our finite frequency argument uses a determinant and
the curvature of a quadratic norm. The angular sums in the earlier
study of short families of lines \cite{Lines,Forms} were used to
estimate arithmetic averages over the ordinates. Here the
coefficients can be chosen arbitrarily on a given line, subject to
the stated size conditions. This freedom is also a limitation when
one wants estimates for the arithmetic mean itself.

Hughes and Rudnick \cite[Lemmas 6--9]{HR} separate squarefree
radicals in their proof of a central limit theorem for counts in
thin annuli. We use a multiplicative version of the separation,
with norm-one elements of distinct quadratic fields. It leaves
one line in the original field after removal of the reference line.
For this line we need a count of relations between quotients of
conjugates. Relevant counts for random multiplicative functions
at polynomial values include the results of Klurman, Shkredov
and Xu \cite{KSX}, Wang and Xu \cite{WX}, and de la Bretèche,
Wang and Xu \cite{BWX}.
We adapt the division of a relation into two groups and the
matrix estimate of \cite[\S\S3--5]{GMP}. Here the norms of the
denominator ideals are comparable to the full polynomial values.
The proof in Section~\ref{sec:opposite} therefore needs no estimate
for large square divisors in short intervals. The Kiefer process
in \cite[\S12]{GMP} arises from empirical distributions of
random multiplicative observations. In the present problem all
randomness comes from one integer frequency.

\subsect{Organization of the proof}
Section~\ref{sec:windows} proves the assertion about smooth
weights directly. Sections~\ref{sec:haar}--\ref{sec:limits} give the two functional
limits. The counting argument for Theorem~\ref{thm:end}, in
Sections~\ref{sec:spacing} and \ref{sec:variance}, can be read
independently of the probabilistic argument, using only
the two kernel estimates \eqref{eq:cubic} and \eqref{eq:DT}
and the expansion \eqref{eq:transition}.
Section~\ref{sec:optimum} optimizes the length.
Section~\ref{sec:rotations}
uses the same grouping of quadratic fields to prove
Theorem~\ref{thm:one} and Corollary~\ref{cor:test}.

\section{From integer frequencies to quadratic fields}\label{sec:haar}

We first account for all relations between the radial factors
belonging to different quadratic fields. This part uses
\eqref{eq:long}. The position of $I$ will play no role.

For each $N$, take a list of the unit complex numbers
$\chi(U_z)$ and $\chi(V_R)$ in the problem. In the Gaussian case
the list may include \eqref{eq:single} as well, using
$x=2\sqrt{|z|^2-1}$ in \eqref{eq:coordinates}.
Write $\U_z,\V_R$ for the coordinates of a random point with
normalized Haar measure on the closure of the simultaneous
integer powers of this list. Thus the mean of a monomial is one
if the corresponding product of the original numbers is one,
and zero otherwise. Negative exponents are allowed.

\begin{lem}\label{lem:transfer}
For any fixed degree, replacing the simultaneous $k$th powers by
the Haar variables in a polynomial of that degree with coefficient
sum in absolute value $N^{O(1)}$ changes its expectation by
$O_A(N^{-A})$ for every fixed $A>0$. This holds under \eqref{eq:long}.
\end{lem}
\begin{proof}
A monomial of degree at most $r$ in the variables and their
conjugates has frequency $\chi(B)$ for a product $B$ of at most
$r$ algebraic numbers from \eqref{eq:UV} or their inverses.
If $\chi(B)\ne1$ then
\begin{equation}\label{eq:gap}
                       |\chi(B)-1|\gg_{r,Q}N^{-C_{r,Q}}.
\end{equation}
Indeed, after multiplying numerator and denominator of each factor
by the conjugate expression, the rational denominator divides a
product of integers of size $O_Q(N^2)$, one for each factor.
The numerators are algebraic integers with all conjugates of
polynomial size. The composite field has degree at most $2^{r+1}$.
For $D<0$ take the norm after clearing denominators in
$B^{w/2}-1$. For $D>0$ the product $B$ stays in a fixed compact
subinterval of $(0,\infty)$ depending on $r,Q$. Subtract
$\varepsilon^{2l}$ with $l$ a nearest integer to
$\log B/(2\log\varepsilon)$. This exponent is bounded, so the
same norm argument and the mean value theorem give
\eqref{eq:gap}. The average of the nonconstant monomial over
$I$ has modulus at most $2/(K|\chi(B)-1|)$.
The constant monomials agree exactly.
\end{proof}

All subsequent moment arguments can therefore be made under Haar.
We also use this for bounds on increments. If each coefficient
contains a factor at most $\Delta$, the error of transfer at
even order $p$ has the additional factor $\Delta^p$ by homogeneity.

\subsect{Separating the radial factors}
Write
\begin{equation}\label{eq:squarefree}
                  R+D=d j^2,\qquad d\ge1\ \text{squarefree},\quad j>0.
\end{equation}
Here $d$ is the squarefree part of the integer $R+D$.
The number $V_R$ belongs to $F_d=\Q(\sqrt{Dd})$, as is seen by
multiplying the numerator and denominator in \eqref{eq:UV} by
$\sqrt d$. We set aside $d=1$ and the possible $d$ for which
$Dd$ is a square. The remaining fields are quadratic, distinct
from $F$ and distinct from one another. Each $V_R$ has norm one
in its own field, and all $U_z$ have norm one in $F$.

Enlarge the list for the Haar construction by a coordinate $e(1/12)$
and by any other factors in $F$ of norm one used below, with the
same character $\chi$. Only fixed finite products of additional
factors of polynomial height will be used in moment transfer.
We use the extra finite coordinate only inside the Haar model.
The moments transferred to and from $I$ are those of the original
sums in Lemma~\ref{lem:transfer}. The extra coordinate gives a
uniform residue modulo 12.
We denote by $\F$ the data of this residue and the coordinates
arising from $F$. When $d=1$, this includes $\V_R$.
The possible rational case $Dd$ square will be estimated separately.

\begin{lem}\label{lem:radial}
Conditionally on $\F$, the families of variables $\V_R$ belonging
to different nonexceptional $d$ are independent.
For $R,R'$ in a common such family and all sufficiently large $N$,
\begin{equation}\label{eq:orth}
 \E(\V_R\mid\F)=\E(\V_R\V_{R'}\mid\F)=0,\qquad
 \E(\V_R\overline{\V_{R'}}\mid\F)=\ind_{R=R'} .
\end{equation}
\end{lem}
\begin{proof}
Fixing the residue gives a translate of Haar measure on the closure
of simultaneous twelfth powers. It suffices to check that all
relations on this subgroup separate by quadratic field. For a finite
list of norm-one elements, let $B_E$ denote the product contributed
by the field $E$ in a proposed relation. In the imaginary case
the relation has the form $\prod_E B_E^{6w}=1$.
In the real case it has the form
$\prod_E B_E^{12}=\varepsilon^{2l}$ for some $l\in\Z$.

For a nonexceptional $F_d$ let $\eta_d$ be the nontrivial quadratic
character of the Galois group of the compositum corresponding to
this field. Apply to the relation the operation
\[
                        b\longmapsto
                \prod_\sigma \sigma(b)^{\eta_d(\sigma)} .
\]
A conjugate of a norm-one element is the element or its inverse.
Orthogonality of distinct characters kills all factors from other
fields, including the right side in the real case. The result is a
positive power of $B_{F_d}$ equal to one. Torsion in a quadratic
field is killed by 12, so the twelfth powers from this field already
give a relation by themselves. Removing all such groups leaves
the relation in $F$. The factorization of Haar moments of all
characters proves the independence, also after translating back.
This argument needs no linear disjointness of the quadratic fields.

Within one nonexceptional field, $V_R$ has small nonzero argument
or logarithm, strictly monotone with $R$ and of constant sign.
Neither $V_R$ nor $V_R V_{R'}$ is torsion for $N$ large.
The same is true of $V_R/V_{R'}$ if $R\ne R'$. The projection
just used proves \eqref{eq:orth}.
\end{proof}

\subsect{A moment calculation}
We record the conditional version used repeatedly. Suppose
$B_j$ are conditionally independent given $\F$, with
$\E(B_j\mid\F)=\E(B_j^2\mid\F)=0$, and $|B_j|\le b$.
Write $V=\sum_j\E(|B_j|^2\mid\F)$ and $S=\sum_j B_j$.
For integers $l\ge1$,
\begin{equation}\label{eq:blockbound}
           \E(|S|^{2l}\mid\F)\ll_l
                      \sum_{j=1}^l b^{2l-2j} V^j .
\end{equation}
Indeed, after expansion each index used must occur at least twice.
For multiplicity $h$ use the conditional second moment times
$b^{h-2}$. If $b\le1$, the same argument gives
\begin{equation}\label{eq:pairing}
 \E(S^i\bar S^j\mid\F)=\ind_{i=j}\,i!\,V^i+
             O_{i,j}\big(b(1+V)^{i+j}\big).
\end{equation}
Every pair must have one conjugate. Repeated indices in the sum
of products of second moments cost a factor $b^2$, which is
absorbed in the error. The corresponding identities for finitely
many sums follow by applying these formulas to their complex
linear combinations and comparing coefficients.

\section{Relations on the opposite line}\label{sec:opposite}

At $m=-1$ both factors in \eqref{eq:UV} are the same element
of $F$. This entire line belongs to $d=1$ in
\eqref{eq:squarefree}. We give a count that replaces its phases,
in fixed moments, by independent uniform phases even on very short
intervals. The proof uses the matrix argument in
\cite[\S\S3--5]{GMP} with signed valuations at split prime ideals.
We provide the details of the change of group.

\begin{lem}\label{lem:opp}
Let $D$ be a nonsquare integer, $A>0$ and $B$ fixed integers.
Write
\[
 X_n=An+B,\qquad P_n=X_n^2-D,\qquad v_n=\frac{X_n-\sqrt D}{X_n+\sqrt D}.
\]
Fix $r\ge1$ and signs $\epsilon_i=\pm1$.
For integers $N$ sufficiently large and $1\le M\le N$ the number
of tuples in $(N,N+M]^r$ with
\begin{equation}\label{eq:relation}
                   \prod_{i=1}^r v_{n_i}^{\epsilon_i}=1
\end{equation}
for which some integer occurs with different numbers of the two
signs is $O_{r,A,B,D}(M^{r/2-1/50})$.
\end{lem}
\begin{proof}
When $M\le N^{1/(2r)}$, put $n_i=N+j_i$. The polynomial
\[
 \frac{\prod_i(T+Aj_i-\epsilon_i\sqrt D)-
       \prod_i(T+Aj_i+\epsilon_i\sqrt D)}{2\sqrt D}
\]
has integer coefficients $O_{r,A,D}(M^r)$ and vanishes at $AN+B$.
The coefficients are smaller in absolute value than this positive
integer. Reducing successively modulo $AN+B$ shows that the
polynomial is zero. Equality of roots, using irrationality of
$\sqrt D$, gives the required matching. Henceforth $N<M^{2r}$.

\subsect{Valuations}
Choose one prime ideal above each split prime $p$. Let $b_n$ be
the vector of valuations of $v_n$ at the chosen ideals.
The other valuations over split primes are their negatives, and
all valuations over nonsplit primes vanish. For integer vectors
of finite support put
\[
           W(b)=\prod_p p^{|b_p|},\qquad q_n=W(b_n).
\]
We write $\NN\mathfrak a$ for the absolute ideal norm in the
maximal order of the field. The norm of the denominator ideal
of $v_n$ is $q_n$.
The common ideal divisor of the two terms in its quotient divides
$(2\sqrt D)$. Consequently
\begin{equation}\label{eq:qsize}
        q_n\mid P_n,\qquad 1\le P_n/q_n\le 4|D|,
                  \qquad q_n\asymp N^2 .
\end{equation}
The vectors $b_n$ are distinct. Otherwise $v_n/v_{n'}$ is a unit
whose two conjugates are close to one. For $N$ large it must be
one, whence $n=n'$. The same argument excludes $b_n=0$.

For auxiliary independent uniform circle variables $Z_p$, write
$Z^b=\prod_p Z_p^{b_p}$. For any fixed $l\ge1$ and $|c_n|\le1$,
\begin{equation}\label{eq:rough}
      \norm{\sum_{N<n\le N+M}c_n Z^{b_n}}_{2l}\le M^{1/2+o(1)} .
\end{equation}
On the unit circle $\T$, with normalized Haar measure, use
\[
 \int_{\T}\Big|\sum_{j\in\Z}a_j z^j\Big|^{2l}\dd z
     \le\left(|a_0|^2+C_l\sum_{j\ne0}j^2|a_j|^2\right)^l
\]
for a finite sum. Terms of first degree in its mean-zero part
integrate to zero. This part is at most
$C(\sum_{j\ne0}j^2|a_j|^2)^{1/2}$ by Cauchy--Schwarz. In the
binomial expansion, powers between 2 and $2l$ of this bound are
handled by the two extremes, with the complementary powers of
$|a_0|$. Iteration by Minkowski in $L^l$ bounds the square of
the left side of \eqref{eq:rough} by
\[
           \sum_n |c_n|^2\prod_{p:\,b_{n,p}\ne0}C_l |b_{n,p}|^2 .
\]
This is $M^{1+o(1)}$ by the divisor bound since $q_n\le M^{O_r(1)}$.
The estimate also holds for the negatives of the vectors.

\subsect{A pivot}
Remove matched pairs first, paying at most $M$ choices per pair.
It suffices to treat the remaining nonempty list without a matched
pair. Continue to write $r$ for its size. The bound
$N\le M^{O(1)}$ still holds with an exponent depending on the
original order. A single vector cannot
give a relation. For $r\ge2$ write $b_i'=\epsilon_i b_{n_i}$ and
use only $\sum_i b_i'=0$. Set $q=q_{n_1}$, $T=M^{1/20}$ and
$D_q(u)=\gcd(q,W(u))$. For two complementary groups of the
remaining slots, with sums $u,v$, we have
\begin{equation}\label{eq:overlap}
 D_q(u)D_q(v)\ge q,\qquad
 D_q(u+b_j')\le D_q(u)\gcd(q,q_{n_j}).
\end{equation}
These inequalities are the triangle inequality at each valuation,
with truncation at $v_p(q)$.

If some such split has both overlaps at least $T$, use the matrix
estimate below. Otherwise start with the empty group and add one
slot at a time. When the first overlap reaches $T$, it must
exceed $q/T$. Hence for some $j\ne1$,
\[
                         \gcd(P_{n_1},P_{n_j})>q/T^2.
\]
If $n_1=n_j$, the signs agree. For $r>2$, by orthogonality and
H\"older the number of tuples with this duplication is at most
\[
       \norm{\sum_n Z^{2b_n}}_2
           \prod_{i\ne1,j}\norm{\sum_n Z^{\epsilon_i b_n}}_{2(r-2)}
                  \le M^{(r-1)/2+o(1)}
\]
by distinctness and \eqref{eq:rough}. For $r=2$ this case is impossible.

For distinct $n_1,n_j$, write $P_{n_1}/P_{n_j}=a/b$ in lowest
terms. Then $a,b\ll T^2$ by \eqref{eq:qsize}, and $a\ne b$.
Each such ratio gives
\begin{equation}\label{eq:smallratio}
            (bX_{n_1})^2-abX_{n_j}^2=D b(b-a).
\end{equation}
If $ab$ is a square, factor the left side. Otherwise count integral
ideal divisors of the right side in $\Q(\sqrt{ab})$.
For each ideal the positive number
$bX_{n_1}+\sqrt{ab}X_{n_j}$ lies in an interval of bounded ratio.
There are $O(1)$ generators in this range, uniformly in the field,
since a real quadratic unit greater than one is at least the golden
ratio, by its trace and norm. In either case there are $M^{o(1)}$
solutions per ratio. The divisor estimate for ideals is uniform
because a rational integer $l\ne0$ has at most $\tau(|l|)^2$
ideal divisors in a quadratic field. For each of the
$O(T^4 M^{o(1)})$ pairs the remaining vector sum is prescribed,
so \eqref{eq:rough} and H\"older give at most
$M^{(r-2)/2+o(1)}$ completions.

\subsect{The matrix estimate}
Fix the split with both overlaps at least $T$. Group these
overlaps in dyadic intervals $[d_i,2d_i)$, so $d_i\ge T/2$ and
$d_1d_2\gg N^2$. For the possible sums $u,v$ let $K(u,v)$ count
the choices of $n_1$ with $u+v=-b_1'$ and both bin conditions.
We may drop the requirement that the tuple have no matched pair
here. Every row has sum at most
\[
                           M^{o(1)}(1+M/d_1).
\]
Indeed, $D_q(u)$ is a divisor of $W(u)\le M^{O_r(1)}$
and divides $P_{n_1}$. The congruence $(An+B)^2\equiv D\bmod h$
has $O_{A,D}(2^{\omega(h)})$ roots modulo $h$. This follows by
lifting roots away from $2AD$. At a fixed prime dividing $2AD$,
the valuation of the fixed nonzero $D$ bounds the number of
square roots uniformly in the exponent, and taking the preimage
under $An+B$ costs at most the fixed local part of $A$.
The pivot then fixes the column. The same bound with $d_2$ holds
for column sums. The square root of the product bounds the
operator norm by
\[
                M^{o(1)}(1+M/T+M^2/N^2)^{1/2}
                              \ll M^{1/2-1/40+o(1)} .
\]
For a group of $r_i$ slots its vector of representation counts
has Euclidean norm at most $M^{r_i/2+o(1)}$ by orthogonality,
H\"older and \eqref{eq:rough}. Applying the matrix to the two
count vectors gives $O(M^{r/2-1/40+o(1)})$ since $r_1+r_2=r-1$.
There are $O_r((\log(2M))^2)$ choices of bins and $O_r(1)$ splits.
All three estimates give the stated saving, also after reinstating
the removed pairs.
\end{proof}

\subsect{Application to the phases}
At $m=-1$ one has $x=X=2an-b$ and $U_z=V_R=v_n$ in
Lemma~\ref{lem:opp}. For fixed $r$, a relation of length $r$
among $\chi(v_n^2)$ and their inverses forces
\eqref{eq:relation}, since every $v_n$ is within $O_Q(N^{-1})$
of one and there is no other period near one.
Consequently in every fixed moment of a sum of these phases with
bounded weights and normalization $1/\sqrt M$, the difference
from the independent uniform circle model is $O_r(M^{-1/50})$
under Haar. This includes mixed moments of finitely many such
sums by expansion. In particular the normalized sums have bounded
moments of each fixed order, and any limiting covariances yield
the corresponding circular Gaussian limits as $M\to\infty$.
The latter statement follows by pairing distinct indices, since
a repeated pair costs $O_r(1/M)$ after normalization.

\section{Moment bounds in horizontal strips}\label{sec:strips}

We now bound a whole group of lines. This will give tightness in
two parameters. For the second field we also need the Gaussian
limit when the height of the strip grows.

\begin{prop}\label{prop:strip}
Let $\mathcal J$ be any interval of $M$ integers in $(N,2N]$,
$1\le M\le N$. Sum over $n\in\mathcal J$ and
$T\le|m-1|<2T$, $|m|\le\delta N$, where $T\ge1$. Put
\[
           Z=\frac{1}{\sqrt{MT}}\sum_z c_z e(k\theta_z),
                       \qquad |c_z|\le1 .
\]
Under \eqref{eq:long}, for every fixed $p\ge2$,
\begin{equation}\label{eq:stripnorm}
 \norm{Z}_p\ll_{p,Q} 1\quad(T\le N^{5/6}),\qquad
 \norm{Z}_p\ll_{p,Q,\eta}T^\eta\quad(T>N^{5/6},\ \eta>0).
\end{equation}
If $T\to\infty$ with $T\le N^{5/6}$ and
$(MT)^{-1}\sum_z|c_z|^2\to v$, then $Z$ converges in law
and moments to $\sqrt v\,G$. In this assertion $M$ may even
be one. The same results hold with $T\le|m-1|<2T$ replaced by
$cT\le|m-1|\le C T$ for fixed $0<c<C$, with constants allowed
to depend on $c,C$.
\end{prop}

Work in the Haar model using Lemma~\ref{lem:transfer}.
We may omit the line $m=-1$ by Section~\ref{sec:opposite},
since it occurs only for bounded $T$. In the proof $\eta>0$
can be arbitrarily small, with constants allowed to depend on it.

\begin{lem}\label{lem:pell}
For the points remaining in the strip and any fixed squarefree
$d>0$ the number satisfying \eqref{eq:squarefree} is
$O_\eta(T^\eta\min(M,T))$, uniformly in $d$. For any prescribed
$R$ the number is $O_\eta(T^\eta)$.
\end{lem}
\begin{proof}
At fixed $m$ the equation
\begin{equation}\label{eq:pellx}
                   X^2-dj^2=D(m^2-1)\ne0
\end{equation}
has $O_\eta(T^\eta)$ solutions. For $d=1$ factor the difference
of squares. For $d>1$ count the ideal divisors of the right side
and use $X+j\sqrt d\asymp N$ as in \eqref{eq:smallratio}.
This proves the bound with $T$ in place of the minimum.

At fixed $n$, completing a different square gives
\begin{equation}\label{eq:pellm}
             (4acm+2abn)^2-4ac d j^2=4aD(an^2-c).
\end{equation}
Here $c\ne0$ since $D$ is nonsquare. For $T\ge N^{1/4}$ the
same divisor argument gives $O_\eta(T^\eta)$ solutions.
In a real quadratic field both embeddings of the generator are
$O_Q(N)$ and their product has magnitude $\asymp_Q N^2$, so
the first embedding ranges over intervals of bounded ratio in
absolute value. An imaginary quadratic field has at most six units.
If $4ac d$ is a square we again factor.

For $T<N^{1/4}$ consider instead the graph
\[
                j=d^{-1/2}\sqrt{4a^2n^2+4abnm+4acm^2+D}.
\]
Its second derivative in $m$ is nonzero and of size
$O_Q(1/(N\sqrt d))$ throughout the interval spanning the strip.
Indeed the numerator after differentiation is a nonzero constant
multiple of $D(c-an^2)$, apart from the factor $d^{-1/2}$.
Three distinct integer points would form a nondegenerate triangle
of area $O_Q(T^3/N)<1/2$ by Taylor's formula about the first
point. This proves the bound with $M$ in the minimum.

Finally, for fixed $R$ and $T\ge N^{1/4}$ count the divisors of
$(R)$ in $F$ using \eqref{eq:coordinates}. For smaller $T$, the
condition $X^2=R+Dm^2$ determines the positive integer $X$
uniquely since consecutive squares have spacing $\gg_Q N$ there.
Only two opposite ordinates are possible.
\end{proof}

\subsect{Small and large squarefree parts}
Let $Z_d$ be the contribution with a given $d$.
Lemma~\ref{lem:pell} gives $\norm{Z_d}_\infty\ll T^\eta$.
We also have
\begin{equation}\label{eq:blocksecond}
                 \norm{Z_d}_2^2\ll T^\eta (T^{-1}+T/N).
\end{equation}
To see this, write
\[
  \frac{X+m\sqrt D}{x+\sqrt D}=A+C\sqrt D,\qquad
  \binom Xm=\begin{pmatrix}A&DC\\ C&A\end{pmatrix}\binom x1 .
\]
The ratio has norm one in the real algebra
$F\otimes_{\Q}\R$, using both real embeddings for $D>0$.
In the small sector its angle or logarithm is determined by
$\theta_z$, and $|C|\ll_Q T/N$, $A$ is close to one.
At a fixed phase the points lie on a line of nonzero slope
$2a C/(A-bC)$ in $(n,m)$ coordinates. Consequently at most
$1+O_Q(MT/N)$ of them have this phase in the strip.
Multiply by the first count in Lemma~\ref{lem:pell} and divide
by $MT$ to obtain \eqref{eq:blocksecond}. This bound includes
the exceptional $d$.

Suppose $T\le N^{5/6}$. For a fixed even moment $p$, take
$0<\alpha<1/(12p)$. By interpolation in \eqref{eq:blocksecond}
the sum of the $Z_d$ for $d\le T^\alpha$ and the exceptional
$d$ is $o_{L^p}(1)$ as $T\to\infty$, since $T/N\le T^{-1/5}$.
Choose $\eta$ small in terms of $\alpha,p$. The same sum costs
$O_p(1)$ for bounded $T$. Its contribution to the sum of the
individual squared coefficients divided by $MT$ is
$O(T^{\alpha-1+\eta})$.

For $d>T^\alpha$, the coordinate $x$ lies in an interval of
length $O_Q(M+T)$, so there are at most
$O_Q(1+(M+T)T^{-\alpha/2})$ possible $j$. For each of these
use the second bound of Lemma~\ref{lem:pell}. Thus
\begin{equation}\label{eq:smallblock}
  \norm{Z_d}_\infty\ll T^\eta
   \frac{\min\{M,T,1+(M+T)T^{-\alpha/2}\}}{\sqrt{MT}}
                       \ll T^{\eta-\alpha/8}.
\end{equation}
If the larger of $M,T$ is more than $T^{\alpha/4}$ times the
smaller, use the smaller one. Otherwise use the count of $j$.

\subsect{The conditional variance}
Keep the nonexceptional $d>T^\alpha$.
By Lemma~\ref{lem:radial} the conditional variance of the sum is
\begin{equation}\label{eq:condvar}
        V=\frac1{MT}\sum_{R\ {\rm kept}}
                      \left|\sum_{z:R_z=R}c_z\U_z\right|^2 .
\end{equation}
Let $V'$ denote the part with two distinct points.
We claim that
\begin{equation}\label{eq:ratio}
      \norm{V'}_\infty\ll T^\eta,\qquad
      \norm{V'}_2^2\ll T^\eta(T^{-1}+T/N).
\end{equation}
The norms here are on the full Haar group.
The first bound follows from the count at fixed $R$.
For the second, a pair $z,z'$ of equal norm contributes frequency
$\chi(\gamma^2)$ with $\gamma=u_z/u_{z'}$, of norm one.
Both conjugates of $\gamma-1$ are $O_Q(T/N)$ by
\eqref{eq:coordinates} and the equality of norms.
The frequency fixes $\gamma$ in this small range around one.

Let $\mathfrak d$ be the denominator ideal of $\gamma$.
For $\gamma\ne1$, the integral ideal
$(\gamma-1)\mathfrak d$ is nonzero. Its norm gives
$\NN\mathfrak d\gg_Q(N/T)^2$. Also $u_{z'}\in\mathfrak d$.
Two distinct possible points $z'$ are therefore separated by
$\gg_Q N/T$ in Euclidean distance in the $(n,m)$ plane,
by applying the norm bound to their difference.
Packing disjoint disks in a rectangle enlarged by their radius
bounds the multiplicity of each frequency by
\[
           O_Q((1+MT/N)(1+T^2/N))\ll_Q MT(T^{-1}+T/N).
\]
There are $O_\eta(MT^{1+\eta})$ pairs in all by
Lemma~\ref{lem:pell}. Orthogonality after grouping equal
frequencies gives the second part of \eqref{eq:ratio}.

\begin{proof}[Proof of Proposition~\ref{prop:strip}]
For $T\le N^{5/6}$, interpolation in \eqref{eq:ratio} gives
bounded moments of $V$ of every fixed order. The part $V'$ tends
to zero in each of these norms as $T\to\infty$. In this statement
$\eta$ can be taken as small as needed independently of the cutoff
on $d$. The diagonal tends to $v$ when the stated hypothesis on
the weights holds. Apply \eqref{eq:blockbound} and
\eqref{eq:pairing} using \eqref{eq:smallblock}, with $\eta<\alpha/8$.
Restoring the discarded terms by H\"older proves the estimates
and the Gaussian moments. For each desired order we take an even
$p$ at least that large before choosing the cutoff.
The limiting Gaussian is determined by its moments.

For $T>N^{5/6}$ we use the bounds
$\norm{Z_d}_\infty\ll T^\eta$ and $V\ll T^\eta$ with
\eqref{eq:blockbound} for all the nonexceptional $d$.
There are at most two other blocks, and $\eta$ is arbitrary.
The proof is unchanged on a fixed multiple of the indicated
range of ordinates.
\end{proof}

\section{Proof of the two functional limits}\label{sec:limits}

A block of fixed height and one of height $N^{2/3}$ behave
differently under summation in the character index. We first
establish the independence that will allow us to consider them
separately.

\begin{lem}\label{lem:joint}
Let $M\to\infty$ and use the range $N<n\le N+M$.
Consider a fixed finite collection of sums
\[
           M^{-1/2}\sum_{n,m} c_z e(k\theta_z)
\]
on fixed finite sets of lines with $m\ne1$, and of sums as in
Proposition~\ref{prop:strip} on $cY\le |m-1|\le CY$, $Y=N^{2/3}$.
All coefficients are bounded. Suppose that within each of the
two groups the inner products of the normalized coefficient
arrays converge. Under \eqref{eq:long} the joint law tends to
that of two independent circular Gaussian vectors with these
limiting covariance matrices, with convergence of all fixed
mixed moments.
\end{lem}
\begin{proof}
We work at a fixed moment order in the Haar model.
For the fixed lines other than $m=-1$, each block $d$ contains
$O(1)$ points by \eqref{eq:pellx}. Its contribution is
$O(M^{-1/2})$, and we may discard the exceptional blocks.
For the conditional variance, a pair of different points of
equal $R$ must have equal $X$ and opposite nonzero ordinates
by the spacing of squares. Its angular frequency is
$\chi(U_z^2)$, distinct for different $n$ on a given line
by strict monotonicity of the argument or logarithm on this
small range. The off-diagonal part of the conditional variance
is therefore bounded and has $L^2$ norm $O(M^{-1/2})$ on the
full Haar group. This works for every linear combination and
gives convergence in each fixed moment norm.

For the large strip make the removals of
Proposition~\ref{prop:strip}. In the joint calculation keep the
small $d$ on the fixed lines, setting only their component in
the large strip to zero. The conditional covariance between a
fixed line and the strip is $O_\eta(Y^{-1/2+\eta})$, since each
point of the fixed line has $O_\eta(Y^\eta)$ partners with its
norm by Lemma~\ref{lem:pell}. Thus the conditional moments
of any linear combination converge to the required Gaussian
moments in any fixed moment norm needed for the calculation,
by \eqref{eq:pairing} and \eqref{eq:ratio}.

The line $m=-1$ is measurable with respect to $\F$.
Its normalized sums have bounded moments of each fixed order,
so they can be multiplied into the conditional calculation by
H\"older. Section~\ref{sec:opposite} gives the independent
circle comparison on this line. Even if its own covariances
do not converge separately, we may pass to subsequences on
which they do. Adding them back gives exactly the covariance
of the full coefficient arrays on the fixed lines.
The resulting limit is independent of the chosen subsequence.
Lemma~\ref{lem:transfer} completes the proof.
\end{proof}

\subsect{Two kernel estimates}
Put $l=m-1\ne0$. For $T\le|l|<2T$ the geometric sum and the
linear interpolation give
\begin{equation}\label{eq:Ddiff}
   |D_{J_R,t}(\theta_z)-D_{J_R,t'}(\theta_z)|
                         \ll \min(|t-t'|,1/T).
\end{equation}
Indeed, the interpolated function has slopes of modulus one
and the geometric sum is $O(1/|\theta_z|)$ before normalization.
Taylor expansion in \eqref{eq:period} gives
\begin{equation}\label{eq:cubic}
       J_R\theta_z=l-\frac{D(m^3-1)}{6R}
                               +O_Q(T/N+T^5/N^4).
\end{equation}
Here $x/\sqrt R=1+O_Q(N^{-2})$, the rounding costs $O_Q(T/N)$,
and the cubic terms of $\arcsin$ and $\arsinh$ have opposite
signs. In particular
\begin{equation}\label{eq:DT}
 |D_{J_R,1}(\theta_z)|\ll_Q b_T/T,\qquad
                   b_T=\min(1,T/N+T^3/N^2).
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:bridge}]
For fixed $l$ we have, uniformly in $n,t$,
\begin{equation}\label{eq:fourier}
 D_{J_R,t}(\theta_z)=D_t(l)+o(1),\qquad D_t(y)=\int_0^t e(yv)\dd v.
\end{equation}
For a finite set of lines and finitely many observations of
\eqref{eq:process}, apply Lemma~\ref{lem:joint}.
At a point common to two sums, the phase of $a_z$ cancels.
The average of the two cutoffs in the $n$ coordinate is
$\min(u,u')+O(1/M)$ for their product.
Thus the contribution of the line $m=1+l$ to the limiting
covariance is $\min(u,u')D_t(l)\overline{D_{t'}(l)}$.
By Parseval,
\[
               \sum_{l\ne0}D_t(l)\overline{D_{t'}(l)}
                       =\min(t,t')-tt'.
\]
For a constant length $\lfloor LN\rfloor$, the argument in
\eqref{eq:fourier} is instead $l/(n/N)$. For $y=n/N\ge1$ the
complete sum in Parseval on $[0,y]$ is $y\min(t,t')$.
Subtracting the zero mode and taking the Riemann sum in $n$
gives \eqref{eq:fixed}.

To justify the tails and tightness, take $p\ge2$ fixed.
The $L^p$ norm of the contribution of the strip $T\le|l|<2T$
to an increment in time is
\begin{equation}\label{eq:mainincrement}
             \ll_{p,\eta} T^{-1/2+\eta}\min(T|t-t'|,1)
\end{equation}
by Proposition~\ref{prop:strip} and \eqref{eq:Ddiff}.
This also holds for the constant length. The sum over dyadic
$T$ is $O_{p,\eta}(|t-t'|^{1/2-\eta})$ for $0<\eta<1/2$.
In particular the tails at each point vanish in every fixed
moment norm. For increments in $u$ use the same estimate, starting
at time zero, on the subinterval of abscissae selected by the
increment and multiply by the square root of the relative
length. For the fractional ends, if $|u-u'|<1/M$ the sum of
the interpolation weights is at most $M|u-u'|$, with
$\sqrt M |u-u'|\le |u-u'|^{1/2}$. For a longer interval
each end costs $O(M^{-1/2})$. We obtain
\begin{equation}\label{eq:tight}
  \norm{\W_N(u,t)-\W_N(u',t')}_p
                \ll_{p,\eta}|u-u'|^{1/2}+|t-t'|^{1/2-\eta}.
\end{equation}
Taking $p=8$, $\eta=1/10$ gives tightness on the square.
For clarity, whenever the $p$th moment of an increment is
$O(\|z-z'\|^{2+\beta})$ for some $\beta>0$, summing Markov's
inequality over the $O(2^{2j})$ edges at dyadic level $j$ bounds
the chance of an edge larger than $2^{-j\beta/(2p)}$ by
$O(2^{-j\beta/2})$. Chaining the edges and using continuity
gives the uniform modulus of continuity in probability.
The fields are zero at the origin.

These arguments give the claimed functional convergence and
moment convergence. For $|a_z|\le1$ the same tightness bound
applies. At $t=1$ all the fixed nonzero modes in
\eqref{eq:fourier} vanish. Their second moments tend to zero
by the bounded strip norms, and then the tails can be removed.
This proves the assertion at the endpoint for bounded weights.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:local}]
Put $v=(n-N)/M$ and $y=(m-1)/Y$.
For $0<c\le|y|\le C$, \eqref{eq:cubic} gives
\[
            J_R\theta_z=m-1-\alpha(v)y^3+o(1),
\]
since $R/N^2=4a^2(1+\ell v)^2+o(1)$ there and $Y^3=N^2$.
Consequently
\begin{equation}\label{eq:transition}
      YD_{J_R,1+s/Y}(\theta_z)=P_s(v,y)+o(1)
\end{equation}
uniformly on the indicated range and $|s|\le B$.
In the geometric sum one may replace the integer terminal
exponent by the real time times $J_R$ at a cost $O(1/J_R)$
in the normalized sum. Also
$J_R(e(\theta_z)-1)\sim2\pi\iii Yy$ and $e(\theta_z)=1+o(1)$.
This proves \eqref{eq:transition}, including the sign of the
cubic phase.

Apply Lemma~\ref{lem:joint} to the fixed lines in $\W_N$ and
to this strip in $\LL_N$. The normalization for the latter is
$1/\sqrt{MY}$ with coefficients as in
\eqref{eq:transition}. The covariance is a Riemann sum for
\eqref{eq:localcov} restricted to $c\le |y|\le C$.
The two truncated limits are independent.

For the tails use \eqref{eq:DT} at time 1 and
\eqref{eq:Ddiff} for the change in time. They give
\[
 |D_{J_R,1+s/Y}(\theta_z)|\ll_{Q,B}
                         T^{-1}\min(1,T/Y).
\]
For a change from $s$ to $s'$ use $T^{-1}\min(1,|s-s'|T/Y)$.
By Proposition~\ref{prop:strip} the $L^p$ norm of a strip
in $\LL_N$ is therefore at most a constant times
\begin{equation}\label{eq:localincrement}
                (1+T/Y)^{5\eta}\sqrt{Y/T}\,\min(1,T/Y).
\end{equation}
Indeed for $T>N^{5/6}$ we have $T^\eta\le(T/Y)^{5\eta}$.
For $0<\eta<1/10$ the dyadic tails on both sides are arbitrarily
small as $c$ decreases to zero and $C$ increases to infinity.
For increments, replacing $T/Y$ in the minimum by $|s-s'|T/Y$
and summing gives $O_{p,\eta,B}(|s-s'|^{1/2-5\eta})$.
The subinterval argument in \eqref{eq:tight} applies unchanged
in $u$. With $p=8$ and $\eta=1/100$ these bounds prove tightness.
They also justify convergence of joint moments by H\"older.
This proves the theorem.
\end{proof}

\subsect{Narrower strips and a single abscissa}
There are two useful variants of Theorem~\ref{thm:local}.
If $H/Y\to\kappa\in[0,\infty]$, the formula
\eqref{eq:localcov} holds with the $y$ integral restricted to
$[-\kappa,\kappa]$. In particular the field tends to zero
at this normalization for $\kappa=0$. Indeed the cutoff in
\eqref{eq:transition} changes only the Riemann sum, since the
two limiting edges have measure zero. All tail and increment
estimates still apply.

For the local process $s\mapsto\LL_N(1,s)$ alone one can drop
$M\to\infty$ entirely, keeping $1\le M\le N$ and $M/N\to\ell$.
This includes the case of one abscissa. Use
Proposition~\ref{prop:strip} in place of Lemma~\ref{lem:joint}
for each linear combination. If $\ell=0$ the dependence on
$v$ in the limiting kernel disappears, so averaging over
even a bounded number of abscissae gives the same covariance.
For $\ell>0$ the Riemann sum argument applies as before.
Bound \eqref{eq:localincrement} gives tightness in the
remaining parameter. The bridge in Theorem~\ref{thm:bridge}
still requires $M\to\infty$.

\section{How many tangents can be close?}\label{sec:spacing}

We now work with the actual frequencies. At spacing $1/K$, the
determinant of two lattice points involves an error of order
$\Delta=N^2/K$. An additional constraint comes from the fact
that their difference is a multiple of a primitive vector.
The size of this multiple matters down to arbitrarily small
positive $\Delta$.

\begin{lem}\label{lem:close}
Let $1\le T\le 2\delta N$. Count ordered pairs of distinct
points of the box in \eqref{eq:error} with $0<|m-1|\le 2T$
at both points and
\[
                        |\theta_z-\theta_{z'}|\le\Delta/N^2 .
\]
For $0<\Delta\le c_1 N$, with $c_1>0$ sufficiently small,
their number satisfies
\begin{equation}\label{eq:close}
 P_T^*(\Delta)\ll_Q
       NT\Delta+N^{3/2}\sqrt\Delta\log(2N)+T^2\log(2N).
\end{equation}
This includes pairs of different points with identical phases.
\end{lem}

\begin{proof}
After an exchange suppose $x\ge x'$ in \eqref{eq:coordinates}.
Write
\[
 z-z'=g(r,s),\qquad g\ge1,\qquad (r,s)\ \text{primitive},
 \qquad d=rm'-sn'.
\]
Here $z,z'$ are column vectors in the original coordinates.
Decompose the Euclidean length of $(r,s)$ into dyadic intervals
$[B,2B)$. Put
\[
 h(r,s)=\sqrt{(r+bs/(2a))^2-Ds^2/(4a^2)} .
\]
We first show that the radical is real and that
\begin{equation}\label{eq:primitive}
 r\asymp_Q B,\quad r>0,\quad |s|\ll_Q BT/N+\Delta/(gN),
 \quad g\ll_Q N/B,\quad |d-h(r,s)|\ll_Q\Delta/g .
\end{equation}

Indeed, write
\[
 \binom Xm=\begin{pmatrix}A&D C\\ C&A\end{pmatrix}\binom x1,
                  \qquad A^2-DC^2=1 .
\]
The element $A+C\sqrt D=(X+m\sqrt D)/(x+\sqrt D)$ has norm one
in $F\otimes_{\Q}\R$, and lies near the identity. Its argument
or logarithm is a fixed multiple of $\theta_z$, by
\eqref{eq:period}. Thus the matrix is a smooth function of
$\theta_z$ with bounded derivative, $A=1+O_Q((T/N)^2)$ and
$C\ll_Q T/N$. Replacing the matrix at $z'$ by the one at $z$
costs $O_Q(\Delta/N)$ in each coordinate of the point.
The difference of the two transformed points is
$(x-x')(A,C)^{\mathsf T}+O_Q(\Delta/N)$ and their determinant is
$x-x'+O_Q(\Delta)$. The difference has length at least one.
Taking $c_1$ and $\delta$ small gives $x-x'\asymp_Q gB$ and
the first four conditions of \eqref{eq:primitive}.
On this cone the square root of the norm has bounded derivative.
Applied to the difference it gives $2ag h(r,s)=x-x'+O_Q(\Delta/N)$.
The determinant equals $2ag d$, which proves the last condition.
For fixed $r,s,g,d$ the second point has $O(N/B)$ possible
positions on its line, by primitivity.

\subsect{Small multiples}
For $s=0$ we have $r=1$ and $d=m'\ne1$, hence $g\ll_Q\Delta$.
There are $O_Q(NT\Delta)$ pairs of this kind. If $s\ne0$, we
may absorb the last term of the bound for $|s|$ in
\eqref{eq:primitive} to obtain $1\le|s|\ll_Q BT/N$.
For $g\le C_2\Delta$ with $C_2$ a large fixed constant depending
on $Q$, there are $O_Q(B^2 T/N)$ vectors and $O_Q(\Delta/g)$
values of $d$ per vector. This costs
\[
        \ll_Q T\Delta\sum_{B} B\log(2+C_Q N/B)\ll_Q NT\Delta ,
\]
where the $B$ sum is dyadic and $B\ll N$.

\subsect{Large multiples and small slopes}
For $g>C_2\Delta$ take $C_2$ large enough that
$|d-h(r,s)|<1/(8a)$. Consider
\[
 F_r(s)=h(r,s)-r-bs/(2a),\qquad
 F_r''(s)=-\frac{Dr^2}{4a^2 h(r,s)^3}.
\]
It vanishes to order two at the origin and $|F_r''|\asymp_Q B^{-1}$
on the entire range under consideration. For $0<|s|\le c_2\sqrt B$
with $c_2$ sufficiently small we have
$0<|F_r(s)|\asymp_Q s^2/B<1/(8a)$. Thus $d=r+bs/(2a)$
by separation of multiples of $1/(2a)$. In particular
$g\ll_Q\Delta B/s^2$. For a given $B$ we get at most
\[
         \ll_Q N\sum_{s\ge1}\min(N/B,\Delta B/s^2)
                              \ll_Q N^{3/2}\sqrt\Delta
\]
pairs, by summing first over $r$ and the positions on the line.

\subsect{The remaining slopes}
For fixed $r$, take $s$ of a fixed sign with $S\le|s|<2S$,
where $S\gg_Q\sqrt B$. The value of $F_r(s)$ is within
$O_Q(\Delta/g)$ of a multiple of $1/(2a)$. There are
$O_Q(S^2/B)$ possible multiples since $|F_r(s)|\ll_Q S^2/B$.
The derivative has constant sign and magnitude $\asymp_Q S/B$,
so for each multiple there are $O_Q(1+\Delta B/(gS))$ integers
$s$. Each allows at most one $d$. Summing over dyadic
$S\ll_Q BT/N$ and then over $r$ gives
\[
        \ll_Q B^2T^2/N^2+B^2T\Delta/(Ng)
\]
triples $(r,s,d)$ at fixed $B,g$. Multiply by $O(N/B)$ and
sum over $g\ll N/B$ and the dyadic $B$. The cost is
$O_Q(T^2\log(2N)+NT\Delta)$. Together with the preceding
estimates this proves \eqref{eq:close}.
\end{proof}

If we include the diagonal, the cost is an additional $O(NT)$.
The bound with this term also holds for $c_1N\le\Delta\le N$.
Indeed partition the phases into intervals of length $c_1/N$.
Only a bounded number of neighboring intervals can be paired
with a given one. Bound each product of populations by the mean
of their squares and apply the estimate at $c_1 N$.

\section{Sharp recovery of the line in mean square}\label{sec:variance}

\begin{proof}[Proof of Theorem~\ref{thm:end}]
We use two positive kernels. For an upper bound we majorize the
frequency interval by a weight with narrow Fourier support.
For the lower bound we use a weight supported inside the
interval whose transform is nonnegative.

\subsect{Upper bound}
Write $\Delta=N^2/K$ and let $E_{k,T}$ denote
\eqref{eq:error} restricted to any subset of
$T\le|m-1|<2T$. For $|a_z|\le1$,
\begin{equation}\label{eq:slice}
 \E_I|E_{k,T}|^2\ll_Q b_T^2
       \left(\frac{1+\Delta}{T}
            +\frac{\sqrt{N\Delta}\log(2N)}{T^2}
            +\frac{\log(2N)}{N}\right)
\end{equation}
with $b_T$ as in \eqref{eq:DT}. Indeed, if $k_0$ is an integer
nearest the center of $I$, the weight
\[
           \left(\frac{\sin(\pi(k-k_0)/K)}
                       {\pi(k-k_0)/K}\right)^2
\]
is bounded below on $I$, with value one at $k_0$. Its Fourier
transform on $\Z$, divided by $K$, is supported on distances
at most $1/K$ from an integer and bounded in modulus by one,
by the Fourier transform of the triangle function.
Phase differences are at most $1/2$ in absolute value.
Thus \eqref{eq:slice} follows from Lemma~\ref{lem:close} with
the diagonal added and a bound $O_Q(b_T^2/(NT^2))$ for each
product of normalized coefficients.

The line $m=1$ drops out of $E_k$. Summing over the other
lines in dyadic ranges, we have
\[
     \sum_T b_T T^{-1/2}\ll N^{-1/3},\qquad
     \sum_T b_T T^{-1}\ll N^{-2/3}.
\]
These follow by splitting the sums at $N^{1/2}$ and $N^{2/3}$.
By the triangle inequality in $L^2(I)$, with normalized
counting measure,
\[
 \E_I|E_k|^2\ll_Q N^{-2/3}(1+\Delta)
     +N^{-5/6}\sqrt\Delta\log(2N)+N^{-1}\log^3(2N).
\]
The first term absorbs both others.

\subsect{Lower bound}
Take $cY\le m\le 2cY$, with $c>0$ small and fixed in terms of
$Q$. In \eqref{eq:cubic} the absolute value of the cubic
correction stays in a closed subinterval of $(0,1/4)$ and the
error is $o(1)$. Thus $|D_{J_R,1}(\theta_z)|\asymp_Q Y^{-1}$
uniformly. There are $\asymp_Q NY$ points and the phases range
over an interval of length $O_Q(Y/N)$.

Choose the $a_z$ on this set so that at $k_0$ each term is its
absolute value. Initially discard the other points. Use the
weight $(1-|k-k_0|/J)_+$ with $J=\lfloor K/2\rfloor$.
It is supported in $I$. After centering at $k_0$ its normalized
Fourier transform is
\[
          \frac1{KJ}\left|\sum_{j=1}^J e(j\theta)\right|^2.
\]
It is nonnegative everywhere and $\gg1$ on $|\theta|\le 1/(4K)$.
The diagonal contributes $\gg_Q 1/Y$. Partitioning the phase
interval into $O_Q(KY/N)$ subintervals of length at most
$1/(4K)$ gives at least $\gg_Q(NY)^2N/(KY)$ pairs in common
subintervals by Cauchy--Schwarz. This gives another lower bound
$\gg_Q\Delta/Y$. Finally fill the discarded set with independent
uniform phases. The expectation over the added phases can only
increase the original mean square, so the supremum for
unimodular coefficients satisfies both bounds.

\subsect{Asymptotic for unimodular coefficients}
Suppose $\Delta=o(1)$ and fix $B_0>1$. Restrict to
\begin{equation}\label{eq:core}
                     Y/B_0\le |m-1|\le B_0Y .
\end{equation}
The error in $L^2(I)$ is $\ll_Q N^{-1/3}(B_0^{-1/2}+o(1))$
by \eqref{eq:slice}. Indeed the last two terms there are
negligible after summing norms on all scales. The first is
bounded on the two tails by summing $b_T/\sqrt T$.

For the restricted sum use a smooth compactly supported weight
$W((k-k_0)/K)$ and sum over all integers with normalization
$1/K$. Poisson summation bounds the weighted average of an
exponential of phase difference $\gamma$ in modulus by
$O_{W,A}((1+K|\gamma|)^{-A})$ for each $A>0$.
Differences larger than $c_1/N$ are negligible by the trivial
count and $K\ge N^2$. For the others apply Lemma~\ref{lem:close}
at $T=B_0Y$ with $\Delta$ replaced by
$\min(2^j\Delta,c_1 N)$, $j\ge0$, with weights $O_W(2^{-3j})$.
By \eqref{eq:DT} each normalized product is $O_{Q,B_0}(N^{-7/3})$.
The total for distinct points is therefore
\[
     \ll_{Q,B_0,W} N^{-2/3}\Delta
             +N^{-5/6}\sqrt\Delta\log(2N)+N^{-1}\log(2N)
                         =o(N^{-2/3}).
\]
The diagonal has multiplier $\int W+o(1)$. Smooth nonnegative
majorants and minorants of the centered unit interval, allowing
an arbitrarily small margin for rounding, give the sharp interval
by positivity of the squared modulus.

On \eqref{eq:core}, \eqref{eq:transition} gives uniformly, for
$v=n/N$ and $y=(m-1)/Y$,
\[
      Y^2|D_{J_R,1}(\theta_z)|^2
        =\left(\frac{\sin(\pi D y^3/(24a^2v^2))}{\pi y}\right)^2+o(1).
\]
Since $|a_z|=1$, the normalized diagonal multiplied by $Y$
is a Riemann sum. The limiting integrand is $O_Q(y^4)$ at the
origin and $O(y^{-2})$ at infinity. Letting $B_0$ tend to
infinity gives \eqref{eq:endconstant}, with a finite positive
constant.
\end{proof}

\section{Choosing the end of an equally weighted block}\label{sec:optimum}

The reciprocal spacing in \eqref{eq:period} closes the bridge.
It need not minimize the smaller error that remains. We now
determine the best continuous radial correction at the scale of
Theorem~\ref{thm:local}. The criterion is the limiting mean
square error with equal weights, so this question is distinct from
the one in Section~\ref{sec:windows}.

For a fixed continuous real function $s$ on $[1/2,3]$ use
\[
       J_R(s)=\left\lfloor
       \frac{Lx}{2a}\left(1+\frac{s(x/(2aN))}{Y}\right)
                             +\frac12\right\rfloor,\qquad Y=N^{2/3}.
\]
Define $E_k(s)$ by replacing $J_R$ in \eqref{eq:error} with
$J_R(s)$, including in the denominator of the block average.
All cube roots in this section are real.

\begin{thm}\label{thm:optimal}
For $|a_z|=1$ and $K/N^2\to\infty$ we have
\begin{equation}\label{eq:opt}
 \lim_{N\to\infty} Y\E_I|E_k(s)|^2
       =\int_1^2|\beta(v)|^{1/3}
                V\left(\frac{s(v)}{\sqrt[3]{\beta(v)}}\right)\dd v,
       \qquad \beta(v)=\frac{D}{24a^2v^2},
\end{equation}
where
\[
       V(t)=\int_\R
              \frac{1-\cos(2\pi(ty-y^3))}{2\pi^2 y^2}\dd y .
\]
There is a unique minimizing profile on $[1,2]$, given by
$s(v)=t_*\sqrt[3]{\beta(v)}$ with $t_*$ the unique minimizer
of $V$ on $\R$. We have
\[
          0.17349<t_*<0.17350,\qquad
          0.8626<V(t_*)/V(0)<0.8627 .
\]
\end{thm}

For example, the optimal correction shortens the block for
$n^2+m^2$ and lengthens it for $n^2-2m^2$. The limiting variance
in either case decreases by a little over thirteen percent.
The order of the root mean square error is unchanged.
This comparison is asymptotic. At finite $N$ the available
height $\delta N/Y$ in the scaled ordinate can still be small,
and the correction need not reduce the actual error.

\begin{proof}
On \eqref{eq:core}, $x/(2aN)=n/N+o(1)$ uniformly, so
\eqref{eq:transition} holds with $v=n/N$, $\alpha$ replaced
by $\beta$, and $s$ replaced by $s(v)$. The extra rounding
costs $O(1/J_R)$ in the normalized block and
$J_R(s)/J_R=1+o(1)$. In \eqref{eq:slice} we can now use
$b_T\ll_s\min(1,T/Y)$ by \eqref{eq:cubic}. The sum of $b_T/T$
is $O_s(Y^{-1}\log(2N))$, still sufficient for the second
term there. For the first term the sum of $b_T/\sqrt T$
outside the central scales is $O_s((B_0Y)^{-1/2})$.
Thus Section~\ref{sec:variance} gives the integral of the
squared limiting kernel. Changing the ordinate variable to
$\sqrt[3]{\beta(v)}\,y$ gives \eqref{eq:opt}.

\subsect{Locating the global minimum}
The integral $V(t)$ is strictly positive. By Plancherel, the
squared $L^2$ distance between the kernels
$(e(ty-y^3)-1)/(2\pi\iii y)$ at $t$ and at zero is $|t|$.
Thus $\sqrt{V(t)}\ge\sqrt{|t|}-\sqrt{V(0)}$. Any improvement
over $V(0)$ occurs in $|t|<4V(0)$.
Twice differentiating gives
\begin{align*}
 V'(t)&=\frac1\pi\int_\R\frac{\sin(2\pi(ty-y^3))}{y}\dd y,\\
 F(t)=V''(t)&=2\int_\R\cos(2\pi(ty-y^3))\dd y .
\end{align*}
The differentiated integrals converge locally uniformly in $t$
by integration by parts on the tails. For $t\le0$ put
$u=|t|y+y^3$ on $y>0$ in the first integral. Apart from the
minus sign the weight on $\sin(2\pi u)$ is
$1/(y(|t|+3y^2))$, strictly decreasing. Pairing successive
half periods proves $V'(t)<0$.

Put $c=4\pi^2/3$. The Airy integral above satisfies
\begin{equation}\label{eq:airy}
                    F''(t)=-ctF(t),\qquad F'(0)=cV(0).
\end{equation}
Indeed, write $F/2$ as the integral of $e(ty-y^3)$ and move
the line to $\R-\iii$. The vertical sides at $\pm R$ cost
$O_t(R^{-2})$ since the modulus at $\pm R-\iii s$ is
$\exp(2\pi s(t-3R^2+s^2))$ for $0\le s\le1$.
On the new line the integrand decays as a Gaussian.
Differentiate twice in $t$ and integrate the derivative in $y$
to get the first identity. One $t$ derivative can be moved back
to the real line with error $O_t(R^{-1})$. Integration by
parts in $V(0)$ then gives the second identity.
Substitution of $u=2\pi y^3$ for $y>0$ yields
\begin{equation}\label{eq:gamma}
 V(0)=\frac{(2\pi)^{1/3}\sqrt3\,\Gamma(2/3)}{2\pi^2},
 \qquad V'(0)=-\frac13,\qquad
 F(0)=\frac{2\sqrt3\,\Gamma(1/3)}{3(2\pi)^{1/3}} .
\end{equation}
Here the sine and cosine integrals follow from the gamma
integral with a factor $\exp(-\eta u)$ and $\eta\downarrow0$,
and $\int_0^\infty\sin(u)\dd u/u=\pi/2$.

For $0\le t\le4V(0)$ we have $q=ct^3<9$.
The two series for $F$ from \eqref{eq:airy} alternate, with
decreasing terms from degree three onward in the first series
and from the start in the second. Hence
\[
 F(t)\ge F(0)\left(1-\frac q6+\frac{q^2}{180}
                    -\frac{q^3}{12960}\right)
                 +F'(0)t\left(1-\frac q{12}\right).
\]
For $q\le6$ this is positive. For $6\le q\le9$ the first
parenthesis decreases to $-17/160$ and the second is at least
$1/4$, while $t>3/4$. The result is again positive since
$F(0)<1.68$ and $F'(0)>2.88$. Strict convexity on this
interval, the sign on the negative axis and the bound outside
the interval give a unique global minimum at $t_*>0$.
The pointwise minimum in \eqref{eq:opt} gives the unique
continuous profile on $[1,2]$.

\subsect{Numerical bounds}
For reproducibility, if $V(t)=\sum_j a_jt^j$, use
\[
 a_0=V(0),\quad a_1=-1/3,\quad a_2=F(0)/2,\qquad
 a_{j+3}=\frac{c(1-j)a_j}{(j+1)(j+2)(j+3)} .
\]
The recurrence follows from \eqref{eq:airy}. To bound the initial
values, for $k=1,2$ integrate the Taylor polynomials of degrees
139 and 140 of $\exp(-u)$ against $u^{k/3-1}$ on $[0,27]$.
Their integrals are the corresponding partial sums of
$3^k\sum_{j\ge0}3(-27)^j/(j!(3j+k))$.
The remaining integral is less than $e^{-27}<10^{-11}$.
This gives
\[
  0.21925390350<V(0)<0.21925390352,\qquad
  1.67637880587<F(0)<1.67637880590 .
\]
For example one may use $3.14159265358979<\pi<3.14159265358980$
in \eqref{eq:gamma}. The recurrence gives $|a_j|\le1$.
Through degree 24 the errors for $V,V'$ on $[0,0.18]$ are below
$10^{-14}$ by the differentiated geometric series.
At $0.1734936$ and $0.1734937$, respectively, the derivative
is less than $-10^{-7}$ and greater than $10^{-7}$.
Bounding each term over this short interval gives
$0.1891316<V(t_*)<0.1891318$. These bounds imply the stated
inequalities.
\end{proof}

\section{Rational rotations on a Gaussian annulus}\label{sec:rotations}

For this section only write $\nu_z=|z|^2$ and
$t_z=\sqrt{\nu_z-1}$, so that $x_z=2t_z$ in our general
notation. The same rotations enter a first moment on the
reference line and a conditional second moment in the annulus.
We start by identifying them.

\begin{lem}\label{lem:directions}
If two distinct elements of $\A_N$ have the same phase
$e(\theta_z)$, then both $t_z$ are integers.
All the elements with $t_z$ integral are parametrized without
repetition, modulo units, by
\begin{equation}\label{eq:param}
  z=r_{q,b}(n+\iii),\qquad N<n\le2N,\qquad n\equiv b\bmod q
\end{equation}
for the pairs of \eqref{eq:bias}. Each $r_{q,b}$ is of the
form $\gamma/\bar\gamma$ up to a unit, with
$(\gamma,\bar\gamma)=1$ and $|\gamma|^2=q$.
\end{lem}
\begin{proof}
For coincident phases we can choose associates of $z,w$ and
a common angle $\phi$ such that
\[
           z=\exp(\iii\phi)(t_z+\iii),\qquad
           w=\exp(\iii\phi)(t_w+\iii).
\]
Then $|z-w|=|t_z-t_w|=|\Im(\bar z w)|$ is a positive integer.
Thus $\exp(\iii\phi)$ belongs to $\Q(\iii)$ and $t_z,t_w$ are
rational with integral squares. Conversely, if $t_z=n$ is an
integer, $z/(n+\iii)$ is a rational rotation.

A rational rotation is an element of $\Q(\iii)$ of norm one.
By unique factorization its valuations at conjugate primes are
opposite, so it has the asserted reduced form. Only primes above
$p\equiv1\bmod4$ occur, one of the two in $\gamma$ at each such
$p$. Consequently the positive generator of
$(\bar\gamma)\cap\Z$ is $q=|\gamma|^2$. This gives the least
rational denominator of the rotation. The natural map
$\Z/q\Z\to\Z[\iii]/(\bar\gamma)$ is an isomorphism by counting.
There is exactly one $b\bmod q$ for which $b+\iii$ maps to zero,
and $b^2\equiv-1\bmod q$. Now $r_{q,b}(n+\iii)$ is integral
exactly when $\bar\gamma$ divides $n+\iii$.

Conversely, for each such root at odd $q$, evaluation
$\iii\mapsto-b$ gives a surjection $\Z[\iii]\to\Z/q\Z$.
Its kernel is an ideal $(\bar\gamma)$ of norm $q$ coprime to its
conjugate since their sum contains $2\iii$ and $q$.
This recovers the rotation uniquely modulo units.
Finally $t_z$ determines $n$ and $z$ then determines the rotation.
\end{proof}

Let $\rho(q)$ be the number of these roots for odd $q$, zero for
even $q$. Counting $\gamma$ in disks gives $\sum_{q\le X}\rho(q)\ll X$.
The number of elements of $\A_N$ with integral $t_z$ is
$O(N\log(2N))$. In fact it is at most
\[
 \sum_{N<n\le2N}\tau(n^2+1)
 \le 2\sum_{d\le2N+1}\#\{N<n\le2N:d\mid n^2+1\}
 \ll N\log(2N)
\]
by divisor pairing. For even $d$ the root count is zero if
$4\mid d$, and $\rho(d/2)$ otherwise.

\subsect{The shift and the product}
Work with the Haar variables of Section~\ref{sec:haar}.
In the annulus the phase before taking powers is
\[
       e(\theta_z)=(z/\bar z)^2
                  \left(\frac{t_z-\iii}{t_z+\iii}\right)^2 .
\]
The coordinates $Y_p$ corresponding to
$(\pi_p/\bar\pi_p)^{4k}$ are independent and uniform on the
circle, also upon fixing the residue modulo 12. Indeed every
finite product with some nonzero exponent has nonzero valuation
at one of the primes, even after raising to the twelfth power.
We may include all these coordinates by using the consistent
Haar laws of finite lists. They belong to $\F$.
By Lemma~\ref{lem:directions} the part of \eqref{eq:single} with
$t_z$ integral is exactly $\RR_N$ under Haar.

For $q\le N$ we have $|M_{q,b}|\le 2/q$. For $q>N$ each
nonzero coefficient has modulus $1/N$ and there are
$O(N\log(2N))$ of them. Thus for every fixed $u>1$,
\begin{equation}\label{eq:tail}
      \limsup_N\sum_{q>B}\sum_b |M_{q,b}|^u\ll_u B^{1-u}.
\end{equation}
The characters $Y_{q,b}$ are distinct. By Hausdorff--Young
the tails in $\RR_N$ are small in each fixed $L^r$, taking
$u=r/(r-1)$ for $r\ge2$. The same argument applies to
\begin{equation}\label{eq:poisson}
                   \PP=\sum_{q,b}\frac{Y_{q,b}}q .
\end{equation}
This identity follows by expanding the Poisson kernels in
\eqref{eq:product} on finite sets of primes and passing to the
limit. The logarithms of the factors are
$2\Re(Y_p)/p+O(p^{-2})$. The independent centered terms have
summable variances. This proves almost sure convergence to a
positive product. The constant Fourier coefficient gives
$\E\PP=1$. For later use, uniformly in $r\ge2$,
\begin{equation}\label{eq:momentgrowth}
           \norm{\PP}_r+\limsup_N\norm{\RR_N}_r\ll r ,
\end{equation}
since $\sum_q\rho(q)q^{-r/(r-1)}\ll r$.

\subsect{The conditional variance on the rest of the annulus}
Write $\nu_z-1=d j^2$ with $d$ squarefree. We have already
accounted for $d=1$. At a fixed even moment order $s\ge2$,
discard $1<d\le N^\eta$ for $0<\eta<1/(s+2)$.
There are $O(N^{1+\eta/2+o(1)})$ such points by summing
$O(N/\sqrt d)$ choices of $j$, using the divisor bound for the
number at each norm. Their phases are distinct by
Lemma~\ref{lem:directions}. The normalized discarded sum has
squared $L^2$ norm $O(N^{-1+\eta/2+o(1)})$ by Haar orthogonality
and supremum norm $O(N^{\eta/2+o(1)})$. Interpolation gives
$o(1)$ in $L^s$.

Condition on $\F$. Each remaining $d$ contributes at most
$N^{-\eta/2+o(1)}$ to the sum in modulus. By
Lemma~\ref{lem:radial} these contributions are conditionally
independent with zero first and unconjugated second moments.
Since $|f(\nu)|=1$, their conditional variance in total differs
by $O(N^{-1+\eta/2+o(1)})$ uniformly from
\begin{equation}\label{eq:annvar}
         V_N=\frac1{N^2}\sum_{\nu}
                   \left|\sum_{\substack{z\in\A_N\\ \nu_z=\nu}}
                                      \U_z\right|^2 .
\end{equation}
Here we restored all omitted norms, including $n^2+1$, only in
the formula for the variance. The same divisor bound justifies
this change.

Every pair of equal norm in \eqref{eq:annvar} satisfies
$z=r_{q,b}w$ up to a unit. The product $\U_z\overline{\U_w}$
is precisely $Y_{q,b}$. Thus the Fourier coefficient of
$Y_{q,b}$ in $V_N$ equals
\[
    \frac1{N^2}\#\{w\in\A_N:\bar\gamma\mid w\}
        =\frac Cq+O\left(\frac1{N\sqrt q}+\frac1{N^2}\right)
                 \qquad(q\le4N^2+1).
\]
Indeed divide the annulus by $\bar\gamma$ and count lattice
points by unit squares, then divide by four. The area before
division by four is $3\pi N^2/q$. The coefficient is zero
for larger $q$ and $O(1/q)$ uniformly. Dominated convergence
in each $\ell^u$, $u>1$, followed by Hausdorff--Young gives
\begin{equation}\label{eq:Vlimit}
                     V_N-C\PP\longrightarrow0
                       \quad\text{in every fixed }L^r,\ r\ge1 .
\end{equation}
The rotations used in this calculation are the same ones that
give the shift.

\begin{proof}[Proof of Theorem~\ref{thm:one}]
Apply \eqref{eq:pairing} conditionally to the retained terms.
By \eqref{eq:Vlimit}, their conditional moments agree up to
$o(1)$ in every required fixed moment norm with those of
$\sqrt{C\PP}\,G$ given the $Y_p$. Multiplying by the appropriate
powers of $\RR_N$ and its conjugate is justified by
\eqref{eq:momentgrowth} and H\"older. We can restore the small
$d$ by the $L^s$ estimate above, taking $s$ at least the degree
of the moment. This proves the moment comparison under Haar.

We give the joint argument before returning to integer
frequencies. Truncate the two fields as in Lemma~\ref{lem:joint}
to fixed lines and $cY\le |m-1|\le C'Y$.
In the joint calculation for each $d$, use the component of each
sum kept in its own truncation, setting the removed components
to zero. Every point in the box has at most $N^{o(1)}$ partners
of equal norm in $\A_N$. The conditional covariances of the
retained annular sum with the fixed lines other than $m=-1$
and with the large strip are therefore bounded respectively by
\[
           \frac{N^{1+o(1)}}{N\sqrt N},\qquad
           \frac{N^{1+o(1)}Y}{N\sqrt{NY}} .
\]
Both tend to zero. The conditional pairing calculation applies
to all these sums together. The only other factors are
$\F$-measurable, including the fixed line $m=-1$.

It is important that this last line becomes independent of the
rotations used in \eqref{eq:product}. For each fixed finite set
of primes, any fixed nonconstant monomial in their $Y_p$ has
frequency different from one, independently of $N$, by
valuation. Every product of fixed length of frequencies on
$m=-1$ and their conjugates is $1+O(1/N)$ by
\eqref{eq:period}. Hence the Haar expectation of the combined
monomial vanishes for all sufficiently large $N$. After first
truncating \eqref{eq:product} by $q\le B$ in both Fourier
series, this gives the desired factorization of mixed moments.
Use \eqref{eq:tail}, \eqref{eq:poisson} and the uniform moment
bounds on the line to let $B$ tend to infinity. As in
Lemma~\ref{lem:joint} we may take subsequences for the
covariances of this line before adding it back.
Restoring the field tails as in Section~\ref{sec:limits} proves
the joint moment comparison. Lemma~\ref{lem:transfer} transfers
the moments of the original sums from Haar to $I$.

To pass to laws take any subsequence and extract a further
subsequence on which every $M_{q,b}$ converges. The shifts on
the common torus then converge in each fixed $L^r$ by
\eqref{eq:tail}. The limiting variable in \eqref{eq:mixture}
has $L^r$ norm $O(r)$ by \eqref{eq:momentgrowth} and
$\norm{G}_r\ll\sqrt r$. Every real linear combination with
finitely many Gaussian field evaluations consequently has an
exponential moment in a neighborhood of zero. Its moments
determine its law. The method of moments and Cramér--Wold
give convergence of finite dimensional distributions.
Tightness of the fields and of the scalar, the latter by
the second moment, gives joint convergence on the extracted
subsequence. Bounded Lipschitz distance metrizes weak convergence
on these spaces, so extraction proves both comparisons, uniformly
in the allowed data.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:test}]
Integrating the translated Gaussian density conditionally gives
\[
 \E_I\exp(-t|A_k(f)|^2)
      =\E\left[\frac1{1+t C\PP}
         \exp\left(-\frac{t|\RR_N|^2}{1+t C\PP}\right)\right]+o(1).
\]
The test on the left is bounded Lipschitz for each fixed $t>0$.
If all coefficients tend to zero, \eqref{eq:tail} gives
$\RR_N\to0$ in $L^2$. Conversely, if some coefficient fails
to tend to zero, extract a subsequence as above on which it
has nonzero limit. By orthogonality the limiting shift is
nonzero on a set of positive probability. Since $\PP$ is finite
almost surely, this gives a strict loss in the displayed test.
Finally, in the case of vanishing coefficients the fourth moment
tends to $2C^2\E\PP^2$. Parseval in \eqref{eq:poisson} gives
\[
      \E\PP^2=\sum_{q\ge1}\rho(q)q^{-2}
         =\prod_{p\equiv1\bmod4}\left(1+2\sum_{j\ge1}p^{-2j}\right),
\]
as claimed.
\end{proof}

\subsect{Assistance and verification}
OpenAI Codex (GPT-6) provided substantial assistance with the
mathematical arguments, writing, literature searches, internal
reviews and finite diagnostic checks. These are proposed proofs.
No part is claimed to have been verified and understood by a human.
The arguments have not been formally verified in Lean.


\begin{thebibliography}{99}
\raggedright
\interlinepenalty=10000
\setlength{\itemsep}{2.5pt}

\bibitem{AGH}
B.~Adcock, M.~Gataric and A.~C.~Hansen,
\emph{Density theorems for nonuniform sampling of bandlimited functions
using derivatives or bunched measurements},
J. Fourier Anal. Appl. \textbf{23} (2017), 1311--1347.
\doi{10.1007/s00041-016-9504-8}. Cited version \arp{1411.0300v2}.

\bibitem{AI}
S.~A.~Avdonin and S.~A.~Ivanov,
\emph{Exponential Riesz bases of subspaces and divided differences},
2001. \arp{math/0103160v1}.

\bibitem{BTU}
T.~Blu, P.~Thévenaz and M.~Unser,
\emph{MOMS: maximal-order interpolation of minimal support},
IEEE Trans. Image Process. \textbf{10} (2001), 1069--1080.
\doi{10.1109/83.931101}. \href{https://bigwww.epfl.ch/publications/blu0101.pdf}{Authors' copy}.

\bibitem{BWX}
R.~de la Bretèche, V.~Y.~Wang and M.~W.~Xu,
\emph{Random multiplicative functions and making squares
from polynomial values}, 2026. \arp{2607.06398v1}.

\bibitem{CM}
F.~Cellarosi and J.~Marklof,
\emph{Quadratic Weyl sums, automorphic functions and invariance principles},
Proc. Lond. Math. Soc. (3) \textbf{113} (2016), 775--828.
\doi{10.1112/plms/pdw038}. Cited version \arp{1501.07661v2}.

\bibitem{EMV}
D.~El-Baz, J.~Marklof and I.~Vinogradov,
\emph{The distribution of directions in an affine lattice:
two-point correlations and mixed moments},
Int. Math. Res. Not. IMRN (2015), 1371--1400.
\doi{10.1093/imrn/rnt258}. Cited version \arp{1306.0028v2}.

\bibitem{HR}
C.~P.~Hughes and Z.~Rudnick,
\emph{On the distribution of lattice points in thin annuli},
AIM 2003-8, 2003. \arp{math/0304129v3}.

\bibitem{Hus}
A.~Hussain, \emph{The limiting distribution of character sums},
Int. Math. Res. Not. IMRN (2022), 16292--16326.
\doi{10.1093/imrn/rnab194}. Cited version \arp{2010.06967v3}.

\bibitem{Kiefer}
J.~Kiefer, \emph{Skorohod embedding of multivariate RV's,
and the sample DF}, Z. Wahrscheinlichkeitstheorie verw. Geb.
\textbf{24} (1972), 1--35. \doi{10.1007/BF00532460}.

\bibitem{KimM}
W.~Kim and J.~Marklof,
\emph{Poissonian pair correlation for directions in multi-dimensional
affine lattices and escape of mass estimates for embedded horospheres},
Ergodic Theory Dynam. Systems \textbf{45} (2025), 218--246.
\doi{10.1017/etds.2024.31}. Cited version \arp{2302.13308v2}.

\bibitem{KSX}
O.~Klurman, I.~D.~Shkredov and M.~W.~Xu,
\emph{On the random Chowla conjecture},
Geom. Funct. Anal. \textbf{33} (2023), 749--777.
\doi{10.1007/s00039-023-00641-y}. Cited version \arp{2202.08767v2}.

\bibitem{KS}
E.~Kowalski and W.~F.~Sawin,
\emph{Kloosterman paths and the shape of exponential sums},
Compos. Math. \textbf{152} (2016), 1489--1516.
\doi{10.1112/S0010437X16007351}. Cited version \arp{1410.7892v1}.

\bibitem{GMP}
B.~Pouly, \emph{Growing moments and sample paths of random
multiplicative functions at polynomial values}, 2026.
\doi{10.5281/zenodo.25207658}.

\bibitem{Lines}
B.~Pouly, \emph{Gaussian primes and Liouville cancellation on
short families of horizontal lines}, 2026. \doi{10.5281/zenodo.25461993}.

\bibitem{Forms}
B.~Pouly, \emph{The prime factors of binary quadratic forms on
short families of lines}, 2026. \doi{10.5281/zenodo.25464753}.

\bibitem{Ron}
A.~Ron, \emph{Factorization theorems for univariate splines on regular grids},
Israel J. Math. \textbf{70} (1990), 48--68. \doi{10.1007/BF02807218}.

\bibitem{RW}
Z.~Rudnick and E.~Waxman, \emph{Angles of Gaussian primes},
Israel J. Math. \textbf{232} (2019), 159--199.
\doi{10.1007/s11856-019-1867-5}. Cited version \arp{1705.07498v2}.

\bibitem{SF}
G.~Strang and G.~Fix,
\emph{A Fourier analysis of the finite element variational method},
in Constructive Aspects of Functional Analysis,
Springer, Berlin, 2011 reprint, 793--840.
\doi{10.1007/978-3-642-10984-3_7}.

\bibitem{Ullrich}
D.~Ullrich, \emph{Divided differences and systems of nonharmonic
Fourier series}, Proc. Amer. Math. Soc. \textbf{80} (1980), 47--57.
\doi{10.1090/S0002-9939-1980-0574507-8}.

\bibitem{WX}
V.~Y.~Wang and M.~W.~Xu, \emph{Paucity phenomena for polynomial
products}, Bull. Lond. Math. Soc. \textbf{56} (2024), 2718--2726.
\doi{10.1112/blms.13095}. Cited version \arp{2211.02908v2}.

\end{thebibliography}
\end{document}